\documentclass[11pt,reqno]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\newcommand{\capvis}{0.692319635}
\newcommand{\lowerKG}{1.444419527405}
\usepackage[letterpaper,margin=1.20in,headheight=14pt]{geometry}
\usepackage[hidelinks,pdfauthor={Nazeeh Abdul-Hadi},
pdftitle={Spherical sign tests and the two-qubit Werner threshold}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\tr}{tr}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\KG}{K_{\mathrm G}(3)}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\vc}{v_{\mathrm c}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\sphere}{S^2}
\newcommand{\firstbound}{0.6919852319914086}
\newcommand{\resbound}{0.0000000343958790}
\newcommand{\errbound}{0.0000000037252904}
\newcommand{\vis}{0.691985193865}
\newcommand{\upper}{1.445117625155}
\newcommand{\explicitvis}{0.691985180778}
\newcommand{\nprofiles}{72}
\newcommand{\sectors}{4096}
\newcommand{\hgrid}{1024}
\newcommand{\cutoff}{2048}
\newcommand{\lastdeg}{4095}
\title[Spherical sign tests and the Werner threshold]{Spherical sign tests and the two-qubit Werner threshold}
\author{Nazeeh Abdul-Hadi}
\date{December 2026}
\begin{document}
\begin{abstract}
We prove that the two-qubit Werner state is Bell local under every
finite family of single-copy binary projective measurements at
visibility $\vis$. The same calculation gives
$K_{\mathrm G}(3)<\upper$ for the real Grothendieck constant
of order three. We average spherical
responses using a squared polynomial filter and certify all
surviving harmonics through degree $\lastdeg$ by integer arithmetic.
A diffusion driven by shared Brownian motions gives a local
model on the entire sphere at the same visibility.
In the opposite direction, using two estimates from Pokutta's
dyadic rotation proof, we obtain a strict lower bound of
$\lowerKG$ on the same constant. We also exclude odd zonal
polynomial kernels through degree nine as witnesses at visibility $173/250$ on the sphere
and on positive quadrature rules of specified strengths. This
exclusion allows arbitrary three-dimensional vector assignments.
We prove locality at visibility $0.704$ if one party uses at most
five measurement axes and at $0.692020$ for six axes. At
$173/250$ we also prove locality for every menu with at most five
distinct nonzero magnitudes of the cross inner products.
Any violation must also have positive score contributions in
each of four disjoint ranges of these magnitudes. The unrestricted
question at this visibility remains open.
\end{abstract}
\maketitle

\section{The visibility question}
For $0\le v\le1$ consider the state
\[
 \rho_v=v\lvert\psi^-\rangle\langle\psi^-\rvert+
 (1-v)I_4/4,\qquad
 \lvert\psi^-\rangle=(\lvert01\rangle-\lvert10\rangle)/\sqrt2 .
\]
Werner's construction \cite{Werner} motivates the question of
how much white noise suffices for locality. We study the critical
visibility $\vc$ for projective measurements in the sense of
\cite{AGT,Zoo}. Each experiment uses one copy and keeps every
outcome. Our target is the single value $v=173/250=0.692$.

For a nonzero finite real matrix $M$, possibly rectangular, put
\begin{align*}
 C(M)&=\max_{a_i,b_j\in\{\pm1\}}
       \left|\sum_{ij}M_{ij}a_i b_j\right|,\\
 Q_3(M)&=\max_{x_i,y_j\in\sphere}
       \left|\sum_{ij}M_{ij}\,x_i\cdot y_j\right|,
 &\KG&=\sup_{M\ne0}Q_3(M)/C(M).
\end{align*}
Here $C(M)>0$, since averaging the square over uniform independent
signs gives $\sum_{ij}M_{ij}^2$.

\begin{theorem}\label{th:main}
For these real constants and measurements,
\[
 \vc>\vis,\qquad \KG<\upper .
\]
The bound $\vis$ is attained by an explicit local model on
the whole sphere. A second model using only mixtures of
responses and Gaussian signs attains $\explicitvis$.
\end{theorem}

In the other direction, Section~\ref{sec:axes} refines the upper
bound on $\vc$ to $\capvis$ using two published estimates.
We also obtain restrictions on both kinds of search.
Theorem~\ref{th:over} proves locality at the target visibility
when $|u_i\cdot w_j|$ takes at most five distinct nonzero values.
It treats arbitrary angles, including configurations where two
such values are arbitrarily close. Theorem~\ref{th:settings}
independently requires at least seven distinct lines on each side
for any violation. Corollary~\ref{cor:thick} extends the
exclusion to neighborhoods of five or six lines. Theorem~\ref{th:windows}
places necessary magnitudes in $(0,0.40)$, $(0.65,0.86)$,
$(0.86,0.97)$ and $(0.97,1]$, as well as in $(0.70,0.89)$.
For an odd real polynomial $k$ of degree at most nine, the
matrix
\begin{equation}\label{eq:grid}
 M_{ij}=a_i b_j\,k(u_i\cdot w_j)
\end{equation}
cannot violate locality at $173/250$ if the weighted nodes are
positive spherical quadratures of even strengths at least $36$ and
$560$, respectively. The vectors used to evaluate $Q_3(M)$ may
differ arbitrarily from the nodes. Theorem~\ref{th:band} states
the corresponding integral and finite bounds. Neither bound
constrains every finite matrix at the target visibility.
Conversely, in Section~\ref{sec:templates} an explicit degree-eleven
kernel excludes a family of local models even when only one party
uses the specified responses. Section~\ref{sec:rotations}
gives an exact maximum with rotational restrictions and a
quantitative condition on the first and third harmonics in any
jointly measurable spherical model.

\subsection{Correlation inequalities recover the entire table}
We recall the equivalence of Ac\'{\i}n, Gisin and Toner
\cite[Theorem~1]{AGT}. For rank-one spin projectors along $u,w$,
the outcome observables are $u\cdot\boldsymbol{\sigma}$ and
$w\cdot\boldsymbol{\sigma}$, with $\boldsymbol{\sigma}$ the Pauli
triple. Both reduced states are $I_2/2$. The singlet has Pauli
correlations $-\delta_{kl}$, and the white noise contributes zero.
Expanding the projectors gives
\begin{equation}\label{eq:joint}
 p(a,b\mid i,j)=\tfrac14(1-ab\,v\,u_i\cdot w_j),\qquad a,b\in\{\pm1\}.
\end{equation}

On finite menus, a local response can be made deterministic by
pre-sampling its outputs for all settings conditional on the shared
variable. Hence the set of local correlation arrays is exactly
$\mathcal C=\operatorname{conv}\{a b^{\mathsf T}:a_i,b_j=\pm1\}$.
Conversely, sample any convex decomposition of a given array
$E\in\mathcal C$, then multiply both lists of signs by the same
independent fair sign. This preserves $E_{ij}$ and sets both means
to zero. The formula for a binary joint law with these means is
$(1+abE_{ij})/4$, so this produces~\eqref{eq:joint} if
$E_{ij}=-v\,u_i\cdot w_j$. Projectors of rank zero or two only
require constant outputs for the corresponding trivial measurements.

The polytope $\mathcal C$ is centrally symmetric and its support
function is $C$. By separation, membership for all choices of
directions is equivalent to $vQ_3(M)\le C(M)$ for every finite
matrix. Flipping one side absorbs the minus sign. Thus
\[
 \vc=1/\KG,\qquad
 \rho_{173/250}\text{ is local on all such menus}
 \ \Longleftrightarrow\ \KG\le 250/173.
\]
Equality suffices, whether or not the supremum is attained. If
$\KG>250/173$, some finite matrix must already have
$173Q_3(M)>250C(M)$.

\subsection{Comparison}
Designolle et al.\ \cite{FW} reached approximately $0.6875$ on
the local side. M\'arton et al.\ \cite[Table~4]{IBB} report a ratio
of approximately $1.438746$ for an $81$-by-$321$ matrix.
Section~\ref{sec:matrices} checks the two dimension-three files
and identifies a discrepancy for the $97$-by-$97$ instance. The
real order-three upper bound of Marseille Team Maths
\cite[Theorem~1.1 and (11.1)]{MTM} is $1.4452157418528$.
Their proof employs a second variation and a mixture of $92$
pairs of spherical signs. With a profile-dependent latitude law,
Pokutta \cite{IOL} obtains $\KG<1.445215237167$, corresponding to
a certified local visibility of $0.691938456143579654902482$.

In the other direction, the sixteen-rotation argument of
\cite{Dyadic} bounds the classical value of a degree-$21$ kernel
with coordinate score one by $0.692355902752$. The quadrature
transfer in that work gives $\KG>1.44434386422$. It improves on
the analytic upper bound $0.692388556$ on $\vc$ of
Singh \cite[Theorem~1.7]{Singh}. Combining Theorems~\ref{th:main} and~\ref{th:lower} gives
\begin{equation}\label{eq:interval}
 \vis<\vc<\capvis,\qquad
 \lowerKG<\KG<\upper .
\end{equation}
Only the lower bound on $\KG$ here uses the large discrete searches
of \cite{Dyadic}. Our proof of Theorem~\ref{th:main} is independent
of those searches.

Marseille Team Maths \cite[Proposition~12.1]{MTM} bound the
ratio for odd kernels through degree five by $1.439399$, even for
arbitrary Hilbert-space vector assignments. The degree-nine
argument also uses an observation in \cite{IOL}. A sign mixture can bound the coordinate score of any
kernel through a specified degree. The degree-$13$ ratio bound
$1.44513429$ there is larger than $250/173$. Our test through
degree nine falls below $250/173$. A rank estimate also handles
kernels whose largest absolute multiplier lies above degree one,
and a one-sided smoothing argument gives the finite statement.

\section{A spherical rounding bound}\label{sec:round}
Use probability area measure $\sigma$ on $\sphere$, and let
$\Pi_n$ be orthogonal projection onto real harmonics of degree $n$.
Normalize Legendre polynomials by $P_n(1)=1$. For a real
orthonormal basis $Y_{n,k}$ the addition formula reads
\[
 \sum_{k=1}^{2n+1}Y_{n,k}(x)Y_{n,k}(y)=(2n+1)P_n(x\cdot y).
\]
It follows by rotational invariance of the projection, uniqueness
of the zonal harmonic and integration of the diagonal.
In particular $|P_n|\le1$. If $R$ is Haar uniform on
$\mathrm{SO}(3)$, then
\begin{equation}\label{eq:rotate}
 \E[f(Rx)g(Ry)]=
 \sum_{n\ge0}\ip{\Pi_n f}{\Pi_n g} P_n(x\cdot y).
\end{equation}
Indeed averaging a degree-$n$ harmonic over a circle at dot
product $t$ multiplies its value at the pole by $P_n(t)$, by
the same zonal identity. Condition on $Rx$ and use
orthogonality. Approximation in $L^2$ suffices since each
argument is uniform and the series is absolutely convergent by
Cauchy--Schwarz. This also covers $t=\pm1$.

\begin{lemma}[Marseille Team Maths, {\cite[Sec.~11.1]{MTM}}]
\label{lem:second}
Choose maximizing directions $x_i,y_j$ of a finite matrix $M$
with positive score $Q=Q_3(M)$. For every $n\ge1$,
\[
 S_n=\sum_{ij}M_{ij}P_n(x_i\cdot y_j)
 \quad\text{satisfies}\quad |S_n|\le Q.
\]
\end{lemma}

\begin{proof}
Set $\lambda_i=\sum_j M_{ij}x_i\cdot y_j$ and
$\mu_j=\sum_i M_{ij}x_i\cdot y_j$.
Perturb $x_i,y_j$ along tangent vectors $u_i,v_j$ and normalize
to unit length. For example the first expansion is
$x_i+t u_i-\frac12t^2\|u_i\|^2x_i+O(t^3)$.
Use nonpositivity of the quadratic term for both $v_j$ and
$-v_j$ to obtain
\[
 2\left|\sum_{ij}M_{ij}u_i\cdot v_j\right|
 \le \sum_i\lambda_i\|u_i\|^2+\sum_j\mu_j\|v_j\|^2.
\]
For $p(x)=\operatorname{Re}(x_1+\mathrm i x_2)^n$ the nonzero
field $Z(x)=x\times\nabla p(x)$ is tangent. Every component is
a degree-$n$ harmonic since the infinitesimal rotations commute
with the Laplacian. Substitute $R^{-1}Z(Rx_i)$ and
$R^{-1}Z(Ry_j)$ with the same random rotation. By~\eqref{eq:rotate}
each expected inner product is $cP_n(x_i\cdot y_j)$, where
$c=\int\|Z\|^2\,d\sigma>0$. Both sums of scalar weights equal $Q$,
so averaging gives $2c|S_n|\le2cQ$.
\end{proof}

\subsection{A polynomial filter with no unresolved tail}
Take pairs of odd functions $f_i,g_i$ with values in $[-1,1]$
and probabilities $w_i$. Define
\[
 c_n=\sum_i w_i\ip{\Pi_n f_i}{\Pi_n g_i}.
\]
Only odd degrees contribute and $\sum_n|c_n|\le1$ by
Cauchy--Schwarz. Let $W$ be a nonnegative polynomial on $[-1,1]$
with integral one against $dt/2$, and put
\[
 d_n=\int_{-1}^1 W(t)P_n(t)\,\frac{dt}{2}.
\]
These multipliers are bounded in absolute value by one and vanish
above the degree of $W$. Spherical convolution with $W$, denoted
$W*g$, multiplies the degree-$n$ projection of $g$ by $d_n$.

Sample a profile pair and a common rotation. Alice uses
$f_i(Rx)$ as her mean, and Bob uses $(W*g_i)(Ry)$.
Each conditional mean is realized by a binary response with an
independent private coin. Formula~\eqref{eq:rotate} gives the local
correlation $A(t)=\sum_n d_n c_nP_n(t)$. Put
\begin{equation}\label{eq:costupper}
 a=d_1c_1,\qquad E=\sum_{n\ge3}|d_n c_n|.
\end{equation}
At the maximizing directions of Lemma~\ref{lem:second} the score
of $A$ is at least $(a-E)Q$, since $S_1=Q$. Locality of $A$ then
gives
\begin{equation}\label{eq:roundbound}
  \vc\ge a-E.
\end{equation}
This argument holds simultaneously for all finite matrix sizes.
All response functions used below are defined on the whole sphere.

\subsection{What a finite number of degrees can determine}
There is a quantitative link between this construction and a search
for witnesses. Let $N=2m-3$, $m\ge2$. For an odd polynomial
$k=\sum_{l\le N}(2l+1)\lambda_l P_l$ put
\[
 C(k)=\sup_{|f|,|g|\le1}\left|\iint f(x)g(y)k(x\cdot y)
                \,d\sigma(x)d\sigma(y)\right|,\qquad
 U_N=\inf_{\lambda_1=1} C(k).
\]
All functions under integrals are measurable. The supremum is
unchanged on restricting to signs, or to odd bounded responses.

\begin{lemma}\label{lem:variance}
With $r_m$ the largest root of $P_m$,
\[
 r_m U_N\le\vc\le U_N,\qquad
 U_N=\max\{c_1:c_3=c_5=\cdots=c_N=0\},
\]
where the maximum uses finite mixtures of odd bounded responses
as above. The constraint list is empty if $N=1$.
\end{lemma}

\begin{proof}
The vectors $(c_1,c_3,\ldots,c_N)$ form a compact, centrally
symmetric convex set. Indeed bounded odd functions with
$|f|\le1$ form a weakly compact subset of $L^2$. Their finitely
many harmonic coordinates have compact image. Taking the
bilinear products and then the finite-dimensional convex hull
preserves compactness. Its support function is $C(k)$. Its last
point on the positive first axis therefore has first coordinate
$U_N$, by separation. A strict separator of a point farther along
this axis must have positive first coordinate, so it can be
normalized to one.

Take $W$ proportional to $(P_m(t)/(t-r_m))^2$, following the
positive filters in \cite{Dyadic}. Then $d_1=r_m$, since
$(t-r_m)W$ has zero integral by orthogonality. The degree is
$2m-2$, so all odd degrees above $N$ disappear. The mixture
realizing the maximum gives exactly the local correlation
$r_m U_N x\cdot y$ after filtering. For the other inequality,
approximate the double integral of $k(x\cdot y)x\cdot y$ by
finite partitions of vanishing diameter, using area weights
and one representative per cell. This integral is one. The finite
sign scores are bounded by $C(k)+o(1)$ uniformly over signs by
extending the signs constantly on each cell and using uniform
continuity of $k$. The finite-menu test proves $\vc\le C(k)$.
\end{proof}

For example $r_m\ge1-3/(m^2+m+1)$ by applying the order-$m$
Gauss rule to the squared polynomial used at the end of
Section~\ref{sec:axes} and to its product with $t$. Their
integral ratio is a convex average of the roots. In particular
$U_N\downarrow\vc$. This explains why an obstruction at one
fixed degree leaves the unrestricted question open.

\begin{corollary}\label{cor:joint}
At $\vc$ the finite-menu laws~\eqref{eq:joint} have a single
local realization with jointly measurable response functions
on the full sphere.
\end{corollary}

\begin{proof}
Let $X$ be the weakly compact space of odd $L^2$ functions
bounded in absolute value by one. It is metrizable since
$L^2$ is separable. Take a weakly convergent subsequence of the
probability laws on $X\times X$ realizing the successive
maxima in Lemma~\ref{lem:variance}. For each fixed degree the
inner product of the two projections is continuous in this
topology by finite rank. Thus the limiting law has $c_1=\vc$
and $c_n=0$ for all $n\ne1$.

To evaluate an element $f$ of $X$, for each $j\ge1$ choose the
least degree cutoff for which its harmonic partial sum differs
from $f$ in $L^2$ norm by at most $2^{-j}$. This cutoff is Borel
by Parseval's identity. The resulting sums are jointly measurable
in $f$ and the point. For each $f$ they converge almost everywhere
to a representative, by summability of the squared errors. Use
the limit clipped to $[-1,1]$, with zero where the limit fails.
A common independent rotation now gives correlation
$\vc\, x\cdot y$ by~\eqref{eq:rotate}. Interchanging expectation
and summation is valid since the sum of absolute projection
products is at most one for each pair. Conditional binary coins,
a reversal on Bob's side and a common fair sign give the claim.
\end{proof}
\subsection{A local rule attaining the rounding bound}\label{sec:diffusion}
The second variation has a probabilistic counterpart. A shared
diffusion lets the two parties remove all the higher harmonics
at a total cost of exactly $E$. In particular the visibility in
\eqref{eq:roundbound} can be realized by a jointly measurable
model, with no separation step for individual menus.

\begin{theorem}\label{th:diffusion}
Suppose a local rule on the sphere has jointly measurable
responses and correlation
\[
 A(t)=a t+\sum_{n=2}^{L} r_n P_n(t),\qquad
 E=\sum_{n=2}^{L}|r_n|<a.
\]
There is a local rule on the sphere with correlation
$(a-E)x\cdot y$ and zero means.
\end{theorem}

\begin{proof}
Put $v_0=a-E$. For $2\le n\le L$ and $1\le j\le 2n+1$
use a real orthonormal harmonic basis as in~\eqref{eq:rotate}
and its homogeneous extension. Define the tangent fields
\[
 Z_{nj}(x)=
 \frac{x\times\nabla Y_{n,j}(x)}
 {\sqrt{n(n+1)(2n+1)}} .
\]
They satisfy
\begin{equation}\label{eq:noise}
 \sum_j Z_{nj}(x)\cdot Z_{nj}(y)=P_n(x\cdot y).
\end{equation}
Indeed the left side is rotation invariant by orthogonal
change of basis. Each component of $Z_{nj}$ is a degree-$n$
harmonic. The diagonal is constant, and its integral is one
since the spherical Dirichlet integral of each $Y_{n,j}$ is
$n(n+1)$ by the Laplace eigenvalue equation.

Share independent standard Brownian motions $B_{nj}$ and an
independent exponential time $T$ of rate $v_0$. Alice and Bob
start at their own inputs $X_0=x$ and $Y_0=y$. They use the
following It\^o equations, with $s$ denoting time.
\begin{align*}
 dX_s&=-\tfrac E2 X_s\,ds+
     \sum_{n,j}\sqrt{|r_n|}\,Z_{nj}(X_s)\,dB_{nj}(s),\\
 dY_s&=-\tfrac E2 Y_s\,ds-
     \sum_{n,j}\sgn(r_n)\sqrt{|r_n|}\,Z_{nj}(Y_s)\,dB_{nj}(s).
\end{align*}
A term with $r_n=0$ is omitted. Each equation uses only the
local input and the shared randomness.

For well-posedness extend each field to an annulus about the
unit sphere by $Z_{nj}(x/\|x\|)$ and multiply by a smooth radial
cutoff equal to one near the sphere and zero near zero and
outside a ball. The coefficients are globally Lipschitz, so
strong solutions exist and are unique
\cite[Chs.~4--5]{Oksendal}. Up to exit from the region where
the cutoff is one, tangency and~\eqref{eq:noise} give
$d\|X_s\|^2=E(1-\|X_s\|^2)\,ds$, and likewise for $Y_s$.
Thus both paths remain on the sphere.

For clarity, jointly measurable evaluations can be obtained
from solutions started at a countable collection of finite
$2^{-k}$-nets. For a given input take a nearest net point at
each level, breaking ties in a fixed order. At fixed $s$ the
mean squared difference from the solution for that input is
at most $e^{Cs}2^{-2k}$, by the It\^o formula for the squared
difference, the Lipschitz bounds and Gronwall's inequality.
Thus for each fixed input and time these evaluations converge
almost surely to the required solution. Take the pointwise
limit wherever it exists on the sphere, using the original
input otherwise. This defines measurable functions of the
input, time and common noise. Independence of $T$ preserves
the assertion at the sampled time.

Let $U_s=X_s\cdot Y_s$. Its drift, including the cross variation,
is
\[
 -E U_s-\sum_{n=2}^{L}r_nP_n(U_s)=v_0U_s-A(U_s).
\]
The stochastic integral has mean zero on every bounded time
interval. Apply the product rule to $e^{-v_0s}U_s$, take
expectations and let time tend to infinity. Boundedness of
$U_s$ and $A$ gives
\[
 x\cdot y=\int_0^\infty e^{-v_0s}\E A(U_s)\,ds
         =\frac1{v_0}\E A(U_T).
\]
Use the original local rule with fresh randomness at $X_T,Y_T$
and multiply both outputs by a common fair sign.
\end{proof}

The construction is an exact probability law. It does not
require a numerical discretization of the stochastic equations.
For the filtered rule of~\eqref{eq:costupper}, take
$r_n=d_nc_n$. To obtain the Werner table, reverse one party's
sign and dilute with independent bits to the desired visibility.
\subsection{A second rule using Gaussian signs}
For a slightly smaller value there is a construction that uses
no diffusion. We also need it for correlations that are exactly
linear on part of the domain.

For every $n$, $P_n(x\cdot y)$ is an inner product of unit vectors
by the addition formula. Krivine's sine construction
\cite{Kri} gives a sign correlation $\tfrac59 P_n(x\cdot y)$.
Here are details with rational slack. For unit vectors $u,v$ of
the same finite dimension, use the orthogonal sum of the odd
tensor powers and put $b=7/8$. Give the component of order $2k+1$
on both sides length
\[
 \sqrt{b^{2k+1}/(2k+1)!}
\]
and unit direction $u^{\otimes(2k+1)}$ or
$(-1)^k v^{\otimes(2k+1)}$, respectively. The squared lengths sum
to $\sinh b<1$, since the terms after the linear one sum to at
most $b^3/(6(1-b^2/20))$. Add separate orthogonal coordinates to
complete both norms to one. The inner product is now
$\sin(b\,u\cdot v)$.

Take signs of the two projections on a common sequence of independent
standard normal coordinates. The sums converge almost surely for
each fixed argument by square summability. Define any value on the
exceptional set. The two normal variables have correlation equal to
the new inner product. By uniform angle in their plane their signs
have correlation $(2b/\pi)u\cdot v$. Since $2b/\pi>5/9$, independent
noise gives the asserted coefficient. All random choices can be
made before the settings are selected.

Use the profile law $A$ with unnormalized weight one. For every odd
$n\ge3$ up to the degree of $W$, add the preceding sign law of degree $n$ with
weight $(9/5)|d_n c_n|$, reversing Bob's output when $d_n c_n>0$.
After normalization the correlation is exactly
\begin{equation}\label{eq:model}
 \frac{a}{1+(9/5)E}\,x\cdot y .
\end{equation}
The weights use finitely many actual integrals. Flip one
side for the singlet, use a shared fair flip to ensure zero means,
and mix with independent uniform bits to decrease the visibility.
This gives the joint probabilities on the full sphere.

\section{The profile certificate}\label{sec:cert}
\subsection{Response functions}
The data consist of $\nprofiles$ pairs with positive integer weights,
normalized by their sum. Write a sphere point as
\[
 (\sqrt{1-z^2}\cos\phi,\sqrt{1-z^2}\sin\phi,z).
\]
A row stores $N=\sectors$ entries, one per equal interval of longitude
on $[0,\pi)$. Extend the response by oddness. The pole values and
boundary ties can be chosen measurably and antipodally. These
choices have zero probability under the common rotation.
An entry $h$ is an integer. Write $|h|=4096j+r$ with $0\le r<4096$
and let $\eta$ be its sign, with $\eta=1$ at zero. Put
$H=\hgrid$. The response on the sector is
\begin{equation}\label{eq:sector}
 \left(1-\frac r{4096}\right)\sgn(z-\eta j/H)
 +\frac r{4096}\sgn(z-\eta(j+1)/H).
\end{equation}
The second term is omitted when $r=0$. Thus the stored entries
specify genuine bounded responses even between meridians.

\subsection{Finding the profiles}
We started with the two height lists of each of the $92$ pairs
from Marseille Team Maths \cite{MTMdata}. We fitted odd Fourier
modes of the heights on the full longitude circle. Moving a boundary
from $h$ to $h+dh$ changes its normalized meridional integral against
a function $q$ by $-q(h)\,dh$ to first order.
This gives derivatives of all projected inner products with respect
to both height functions.

For clarity, a step of the numerical search is described here.
Let $v_i$ collect the trial cross coefficients, $J_i$ their
Jacobian and $w_i$ the current probabilities. Use a positive step
size $\eta$ and an entropy penalty $t>0$. With $z_1=1$ we
approximately minimize
\[
 t\log\sum_i w_i
 \exp\left(\frac{v_i^{\mathsf T}z+
  \eta\|J_i^{\mathsf T}z\|^2/2}{t}\right)
\]
with a small quadratic regularizer. The quadratic term is the
maximum of $z^{\mathsf T}J_i u-\|u\|^2/(2\eta)$ over displacements
$u$. Its maximizing displacement gives the proposed boundary move,
and the normalized summands give the proposed probabilities.
The move trades first-degree correlation against the residuals at
higher degrees. We increased the number of degrees, quantized the
boundaries and optimized the mixture using the linear inequalities
for the absolute values in~\eqref{eq:costupper}. At high degrees we
also used small least-squares corrections to the interpolated
boundaries of the heaviest profiles, solving the linearized
moment equations and recomputing their residuals. A sparse
correction used every eighth sector. We then adjusted lower
degrees by a correction interpolated over the full grid.
No claim requires an
optimizer to have reached a maximum. The data alone specify the
functions used in the proof.

\subsection{Normalization of the projections}
For $0\le m\le n$, use the latitudinal factor
\[
 q_{nm}(z)=\left(\frac{(2n+1)(n-m)!}{(n+m)!}\right)^{1/2}
 (1-z^2)^{m/2}P_n^{(m)}(z).
\]
Here the superscript denotes the $m$th derivative. The complex
harmonics $q_{nm}(z)e^{\mathrm i m\phi}$ and the conjugates for
$m>0$ are orthonormal for $\sigma$. In particular
$|q_{nm}|\le\sqrt{2n+1}$. For odd $n$ define
\[
 U_{nm}(h)=\int_{-1}^1 \sgn(z-h)q_{nm}(z)\,\frac{dz}{2}.
\]
It equals $\int_h^1 q_{nm}(z)\,dz$ for even $m$,
and $-\int_0^h q_{nm}(z)\,dz$ for odd $m$.
In particular $U_{nm}(-h)=(-1)^m U_{nm}(h)$.
Let $U_j$ be the corresponding convex combination on sector $j$,
now numbering sectors from zero. With $\operatorname{sinc}x=\sin x/x$
and $\operatorname{sinc}0=1$ a coefficient, up to complex conjugation,
is
\begin{equation}\label{eq:hcoeff}
 F_{nm}=\frac1N\operatorname{sinc}\left(\frac{m\pi}{2N}\right)
   \sum_{j=0}^{N-1}U_j\,e^{\mathrm i m\pi(j+1/2)/N}.
\end{equation}
The two half-circles contribute equally by oddness. Thus no
sampling error enters the longitude integral.
For each pair sum $\operatorname{Re}(F_{nm}\overline{G_{nm}})$
with multiplicity one for $m=0$ and two for $m>0$.
For energy replace that product by $(|F_{nm}|^2+|G_{nm}|^2)/2$.
Finally average over profiles.

\subsection{The squared filter and the certified comparisons}\label{sec:comp}
Use $K=\cutoff$ and $L=2K-1=\lastdeg$. We need a polynomial
whose square is concentrated near $t=1$. A rational approximation
to a tapered sum of projection kernels works well. Put
$D_0=(K+1)^2$, $u_j=j(j+1)/D_0$, $R_0=2^{108}$ and define
\begin{align}
 b_j&=\left\lfloor R_0(1-u_j)
 (1-89u_j/200+7u_j^2/100)\right\rfloor,\qquad 0\le j\le K,
 \label{eq:taper}\\
 B(t)&=\sum_{j=0}^K (2j+1)b_j P_j(t),\qquad
 W(t)=\frac{B(t)^2}{\sum_{j=0}^K(2j+1)b_j^2}.\nonumber
\end{align}
Orthogonality gives $\int W(t)\,dt/2=1$ on $[-1,1]$. Its degree
is $2K$. Consequently the last odd degree needed
in~\eqref{eq:costupper} is exactly $L$.

Here is a way to compute the multipliers as exact fractions.
Let $q_{nj}$ be the coefficient of $P_j$ in $P_n B$.
Set $q_{-1,j}=0$ and use zeros outside the support. Then
\begin{align}
 nq_{nj}&=(2n-1)\left(
    \frac{j}{2j-1}q_{n-1,j-1}+\frac{j+1}{2j+3}q_{n-1,j+1}\right)
    -(n-1)q_{n-2,j},\label{eq:filterrec}\\
 d_n&=\frac{\sum_{j=0}^K b_j q_{nj}}{\sum_{j=0}^K(2j+1)b_j^2}.
 \nonumber
\end{align}
This is the Legendre recurrence, applied also to multiplication
by $t$. To reach $j\le K$ at $n\le L$, it suffices to retain
$j\le\min(n+K,3K-n-1)$ at step $n$. The program scales all
$q$ by $\operatorname{lcm}(1,\ldots,4K+1)$ and checks the
remainder of every integer division is zero.

Denote the computed averages of the profile projections by
$\widehat c_n$. Appendix~\ref{sec:arith} proves
\begin{equation}\label{eq:tau}
 \sum_{n\le L}|c_n-\widehat c_n|
 \le\tau=2\Delta+\Delta^2,\qquad \Delta=K/2^{40}.
\end{equation}
Define $A_0=d_1\widehat c_1$ and
$E_0=\sum_{3\le n\le L}|d_n\widehat c_n|$.
The outward comparisons, including all the nonzero odd
multipliers, are
\begin{equation}\label{eq:outcomes}
\begin{aligned}
 A_0&\ge\firstbound,\\
 E_0&\le\resbound,\\
 \tau&\le\errbound .
\end{aligned}
\end{equation}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Since $|d_n|\le1$, a single charge $\tau$ covers the first
coefficient and the residual together. By~\eqref{eq:roundbound}
and~\eqref{eq:tau},
\[
 \vc\ge a-E\ge A_0-E_0-\tau>\vis .
\]
The reciprocal of the penultimate lower bound is less than
$\upper$. Theorem~\ref{th:diffusion} realizes the same lower
bound on the whole sphere. For the Gaussian rule, use $a\ge A_0-\tau$ and
$E\le E_0+\tau$ separately in~\eqref{eq:model}, obtaining
\[
 \frac{a}{1+(9/5)E}
 \ \ge\ \frac{A_0-\tau}{1+(9/5)(E_0+\tau)}>\explicitvis .
\]
All comparisons use the integers in \texttt{profiles.json}
and the estimates just stated. This proves both claims.
\end{proof}
\section{Which zonal kernels can witness a violation?}
\label{sec:band}

A different use of the sign profiles gives a restriction on Bell
inequalities. We shall allow the vector assigned to a node of a rule
to be chosen independently of its position. This distinction matters
when the largest multiplier occurs above degree one.

Write $D=\{1,3,5,7,9\}$ and put
\begin{equation}\label{eq:poly}
 k(t)=\sum_{l\in D}(2l+1)\lambda_l P_l(t),\qquad
 \max_{l\in D}|\lambda_l|=1.
\end{equation}
For probability measures $\alpha,\beta$ on the sphere, define
\[
 B(X,Y)=\iint k(x\cdot y)\, X(x)\cdot Y(y)\,d\alpha(x)d\beta(y).
\]
Write $Q_3(k)$ for the supremum of $|B|$ on measurable maps into
$S^2$, and $C(k)$ for the supremum with scalar signs. For positive
rules, these are precisely the two optima of the matrix in
\eqref{eq:grid}, with independent choices even at repeated nodes. Formally, a rule
is a measure on its weighted indices, and each harmonic is pulled
back along the map from indices to nodes.
A rule has even strength $t$ if it integrates all even spherical
polynomials of degree at most $t$ exactly with respect to $\sigma$.

\begin{theorem}\label{th:band}
For every~\eqref{eq:poly}, the following bounds hold.
\begin{enumerate}
\item For $\alpha=\beta=\sigma$, we have $C(k)>0.692026\,Q_3(k)$.
\item For positive rules of even strengths at least $36$ and $560$,
in either order, we have $C(k)>(173/250)Q_3(k)$.
\end{enumerate}
\end{theorem}

For example, take $s/2$ positive Gauss--Legendre heights of even
order $s$ with their ordinary weights for $dt$, and $2s$ equally
spaced longitudes at each height with uniform conditional weights.
The resulting $s^2$ nodes have even strength $2s-2$. Indeed, adjoining
the antipodes with half weights permits longitude averaging of each
monomial of degree less than $2s$. Its surviving term is a polynomial
in the height, integrated by the Gauss rule. Thus the theorem
applies, for instance, at orders $20$ and $282$. The conclusion
concerns the Bell functional. Other matrices on the same pair of
menus remain possible.

\subsection{How much of a three-component field can occupy one degree?}
Let $Y_l$ be a column of $d=2l+1$ real orthonormal harmonics of
degree~$l$. The coordinates are orthonormal also under any rule
of even strength at least $2l$. Write
\[
 X_l=\int X(x)Y_l(x)^{\mathsf T}\,d\alpha(x),
 \qquad b_l(X)=\|X_l\|_{\mathrm F}^2.
\]
Here and below the projection is made using the measure on the
relevant side. Bessel's inequality gives $\sum_{l\in D}b_l(X)\le1$.
For a single degree, the restriction to three components carries
information beyond Bessel's inequality.

\begin{lemma}\label{lem:rank}
For $l=3,5,7,9$ and even strength at least $4l$,
$b_l(X)\le 1-\delta_l$, where
\[
 (\delta_3,\delta_5,\delta_7,\delta_9)
 =(0.034,0.032,0.027,0.024).
\]
\end{lemma}

\begin{proof}
If $s=\|X_l\|_{\mathrm F}$ is positive, put $A=X_l/s$, $H=A^{\mathsf T}A$,
$p=\lambda_{\max}(H)$ and $Z(x)=Y_l(x)^{\mathsf T}H Y_l(x)$.
Then $H$ has trace one and rank at most three. The addition formula
and Cauchy--Schwarz give
\begin{equation}\label{eq:rankstart}
 0\le Z\le dp,\qquad
 \int Z\,d\alpha=1,\qquad
 s=\int X\cdot A Y_l\,d\alpha\le\int\sqrt Z\,d\alpha .
\end{equation}
Consider $\mathcal L:H\mapsto Y_l^{\mathsf T}H Y_l$ from real
symmetric matrices with the Frobenius inner product into the even
polynomials through degree $2l$ with surface inner product.
The kernel of $\mathcal L\mathcal L^*$ is
$(Y_l(x)^{\mathsf T}Y_l(y))^2=d^2P_l(x\cdot y)^2$.
The eigenvalue on degree $2k$, $0\le k\le l$, is
\begin{equation}\label{eq:gaunt}
 g_{lk}=\frac{d^2}{2}\int_{-1}^1 P_l(t)^2 P_{2k}(t)\,dt
 =\frac{d^2(l+k)!^2(2k)!^2(2l-2k)!}
 {(l-k)!^2 k!^4 (2l+2k+1)!}.
\end{equation}
Only $l\le9$ is required here. One can check every equality in
\eqref{eq:gaunt} by multiplying the Legendre polynomials and replacing
$t^{2a}$ by $1/(2a+1)$ in the normalized integral.

All these eigenvalues are positive and
$\sum_{k=0}^l(4k+1)=d(d+1)/2$. Thus $\mathcal L$ is invertible.
The identity matrix maps to a constant and the traceless subspace
maps to its orthogonal complement. With $g_l=\min_{1\le k\le l}g_{lk}$,
exactness through degree $4l$ gives
\begin{align*}
 \int(Z-1)^2\,d\alpha
 &=\|\mathcal L(H-I_d/d)\|_{L^2(\sigma)}^2\\
 &\ge g_l\left(\tr(H^2)-1/d\right)
 \ge g_l\left(p^2+\tfrac12(1-p)^2-1/d\right).
\end{align*}
The last inequality puts the remaining trace in at most two
eigenvalues. On the other hand,
\[
 \int (Z-1)^2\,d\alpha\le
 (1+\sqrt{dp})^2\int (\sqrt{Z}-1)^2\,d\alpha
 \le 2(1+\sqrt{dp})^2(1-s).
\]
For completeness the rational comparisons use the following values.
\begin{center}
\begin{tabular}{c@{\qquad}c@{\qquad}r@{\qquad}r}
$l$ & $g_l$ & $100a$ & $10^6 e$\\ \hline
3 & $14/11$ & 174 & 34295\\
5 & $5390/4199$ & 226 & 32261\\
7 & $122472/96577$ & 268 & 27185\\
9 & $450604/351509$ & 306 & 24146
\end{tabular}
\end{center}
Using $2\sqrt{dp}\le a+dp/a$, the quadratic
\[
 g_l\left(p^2+\tfrac12(1-p)^2-1/d\right)
       -e\left(1+a+(1+1/a)dp\right)
\]
has positive leading coefficient and negative discriminant in each
row. Consequently $s<1-e/2$ and $(1-e/2)^2<1-\delta_l$.
\end{proof}

Replace $k$ by $-k$ if needed, so that $\lambda_i=1$ for some
$i\in D$. Pick $j\ne i$ with $|\lambda_j|$ largest among the remaining
multipliers. Set $\delta_1=0$. Applying $2ab\le a^2+b^2$ to the
two projection norms and using Lemma~\ref{lem:rank}, we obtain
\begin{equation}\label{eq:vectorcap}
 |B(X,Y)|\le\sum_{l\in D}|\lambda_l|\frac{b_l(X)+b_l(Y)}{2}
 \le 1-\delta_i+\delta_i|\lambda_j|.
\end{equation}
This holds simultaneously for every pair of real three-component
assignments.

\subsection{Passing sign tests to a finite rule}\label{sec:transfer}
For a pair of odd signs $f,g$ let $c_l=\langle\Pi_l f,\Pi_l g\rangle$
under $\sigma$. The continuous sign test has score
$\sum_l\lambda_l c_l$. To transfer it, let $r$ be the largest zero
of $P_{277}$ and let $W$ be the square of $P_{277}(t)/(t-r)$
normalized to integrate to one against $dt/2$. This is the positive
filter used in the quadrature method of \cite{IOL}. Here only the
side carrying the higher strength rule needs to be smoothed. Its
multipliers satisfy
\begin{equation}\label{eq:mu}
 \mu_l=\tfrac12\int_{-1}^1 W(t)P_l(t)\,dt,\qquad
 \mu_1=r,\qquad 0\le1-\mu_l\le\tfrac12l(l+1)(1-r).
\end{equation}
Indeed $(t-r)W$ integrates to zero by orthogonality, and
$|P_l'|\le l(l+1)/2$ follows by summing the expansion of $P_l'$
in lower Legendre polynomials of opposite parity. Integer recurrence
gives $P_{277}(0.9999624)<0$, hence $1-r<47/1250000$.
At $t=a/b$ use $u_n=n!b^nP_n(t)$ with
$u_0=1$, $u_1=a$ and $u_{n+1}=(2n+1)a u_n-n^2b^2u_{n-1}$.

Assume $\beta$ has even strength at least $560$. For a shared
uniform rotation $R$, use $f(Rx)$ and the response with conditional
mean $(W*g)(Ry)$, where $*$ denotes spherical convolution with
probability area measure. This mean belongs to $[-1,1]$ by positivity.
As $g$ is odd, $W*g$ has degree at most $551$. For fixed $x$ and $R$
the product with $k(x\cdot y)$ is even of degree at most $560$ in
$y$. Thus integration in $y$ is exact. The result is
$\sum_l\lambda_l\mu_l(\Pi_l g)(Rx)$. Multiplying by $f(Rx)$ and
averaging over $R$ now gives $\sum_l\lambda_l\mu_l c_l$ at every
$x$. This last step needs only unit mass on the other side.

\subsection{The finite comparisons}\label{sec:finite}
Each test uses a signed rational mixture $b_l=\sum_p w_p c_{pl}$
of the $29$ profile pairs specified below, with $\sum_p|w_p|=1$.
A negative sign reverses one response. In the continuous case set
$\epsilon(b)=0$. In the finite case set
\[
 \epsilon(b)=\frac{47}{2500000}\sum_{l\in D}l(l+1)|b_l|.
\]
By~\eqref{eq:mu}, $C(k)\ge\sum_l\lambda_l b_l-\epsilon(b)$.

Write $v_*=0.692026$ for the sphere, and $v_*=173/250$ for finite
rules. For $i,j$ in~\eqref{eq:vectorcap} choose $s\in\{\pm1\}$
with $s\lambda_j=|\lambda_j|$. The tested excess is
\begin{equation}\label{eq:slack}
 b_i-\sum_{l\ne i}\left|b_l-
   v_*\delta_i s\,\mathbf1_{l=j}\right|
   -v_*(1-\delta_i)-\epsilon(b).
\end{equation}
Positivity proves $C(k)>v_*(1-\delta_i+\delta_i|\lambda_j|)$
by $|\lambda_l|\le1$. One test suffices at $i=1$.
For each other $i$ there are eight tests, covering all $j$ and
both signs. The table gives lower bounds on the smallest excess,
in units of $10^{-12}$.
\begin{center}
\begin{tabular}{crr}
Leading degree & Sphere & Positive rules\\ \hline
1 & 140145 & 119962\\
3 & 545334835 & 405428579\\
5 & 1293452249 & 938477100\\
7 & 2319785518 & 1628884238\\
9 & 23028197300 & 21853741815
\end{tabular}
\end{center}

\begin{proof}[Completion of the proof of Theorem~\ref{th:band}]
The file \texttt{degree9.json} specifies five pairs of graphs and
twenty-four further pairs. A graph has $1024$ equal longitude sectors
on $[0,\pi)$. Each entry $u$ gives the positive polar interval
$[0,u\pi/2048)$. For each of the other pairs there are $256$
sectors on the same half-circle. Consecutive pairs of entries in
each row give the endpoints of the positive polar intervals in units
of $\pi/512$. Complete by oddness and break boundary ties measurably.
The weights in \texttt{linear} and in each row of \texttt{tests}
are divided by their sum of absolute values. Degree indices in the
file start at zero in the increasing list $D$.

Two independent moment evaluations use directed integer intervals.
The first,
\texttt{degree9.py}, integrates in the harmonic basis, expanding
$\sin^{m+1}\theta\,P_l^{(m)}(\cos\theta)$ as a trigonometric
polynomial and integrating the longitude factors exactly up to the
enclosures. Here $P_l^{(m)}$ denotes a derivative. The second,
\texttt{cartesian.py}, computes the moments of Cartesian monomials
and uses
\[
 c_l=(2l+1)\iint f(x)g(y)P_l(x\cdot y)\,d\sigma(x)d\sigma(y).
\]
It expands each power of $x\cdot y$ by the multinomial theorem.
Both signs are odd, so the two half-sphere formulas include the
antipodal half with the same weight. The second check integrates
powers of sine and cosine by parts. The checks use different
precisions and arctangent series for $\pi$. Repeated half-angle
identities enclose the trigonometric values on each grid. Substituting
the resulting intervals in~\eqref{eq:slack} gives the stated positive
bounds. The Cartesian check also verifies the four spectral minima
by monomial integration, evaluates the root test by the Rodrigues
formula and minimizes each affine comparison on the $16$ vertices
of the four free multiplier coordinates.
Equation~\eqref{eq:vectorcap} completes the argument.
\end{proof}
\section{Intervals that a violation must meet}\label{sec:windows}
The next results concern the requested visibility $v=173/250$.
They constrain the relative directions of Alice's and Bob's
measurements, without bounding the number of settings.

\subsection{A signed functional}
Let $t_{ij}=u_i\cdot w_j$. Suppose, after reversing $M$ if needed,
that $Q=\sum M_{ij}t_{ij}>C(M)/v$. These directions need not
maximize the score. Define
\[
 L(p)=\frac1Q\sum_{ij} M_{ij}t_{ij}p(t_{ij}^2)
     =\sum_{s}\alpha_s p(s),\qquad L(1)=1 .
\]
Here equal squared overlaps $s>0$ are grouped, and zero weights
are dropped. The weights can be negative. Write
$r_j(x)=P_{2j+1}(\sqrt{x})/\sqrt{x}$, a polynomial including at
zero. By the sign correlation $5P_{2j+1}/9$ constructed in
Section~\ref{sec:round},
\begin{equation}\label{eq:unifmom}
 |L(r_j)|<h=9v/5.
\end{equation}

\begin{theorem}\label{th:windows}
The probabilities at $v$ are local for any menu whose set of
magnitudes $|u_i\cdot w_j|$ misses at least one of the intervals
\begin{equation}\label{eq:windows}
 (0,0.40),\quad(0.65,0.86),\quad
 (0.86,0.97),\quad(0.97,1],\quad (0.70,0.89).
\end{equation}
A violating score requires a positive grouped weight $\alpha_s$
in each interval for $\sqrt s$. In particular it needs at least
four positive weights, since the first four intervals are disjoint.
\end{theorem}

\subsection{Moving the error into a prescribed interval}
Take a filtered sign law $A(t)=\sum A_l P_l(t)$ and a continuous
odd function $J(t)=\sum x_lP_l(t)$ with absolutely summable
coefficients. Use the correction in~\eqref{eq:model}, now
cancelling $A_l+x_l$ at every odd degree $l\ge3$.
With $E_J=\sum_{l\ge3}|A_l+x_l|$ the new local correlation is
\begin{equation}\label{eq:windowlaw}
 \frac{(A_1+x_1)t-J(t)}{1+(9/5)E_J}.
\end{equation}
The countable mixture is well-defined by absolute convergence.
Hence if $A_1+x_1>v(1+(9/5)E_J)$, the law covers every pair at
which $J$ vanishes, after a singlet sign reversal, shared fair
flip and dilution. If instead we use a matrix with
$vQ>C(M)$, the same comparison forces
\[
 \sum_{ij} M_{ij}J(t_{ij}) >
 \big(A_1+x_1-v(1+(9/5)E_J)\big)Q>0.
\]
Thus for $J(t)\ge0$ at $t>0$ a positive grouped contribution is
needed where $J$ is nonzero. More quantitatively, suppose
$J(t)/t\le M_J$ on its positive support, with $M_J>0$.
Then
\begin{equation}\label{eq:grouped}
 \sum_{s:\ J(\sqrt{s})>0}\max(\alpha_s,0)>
 \frac{A_1+x_1-v(1+(9/5)E_J)}{M_J}.
\end{equation}
Indeed $J(t)/t$ is even, so grouping the matrix sum and
discarding negative contributions gives the inequality.

For each of the five intervals with endpoints $a,b$, take
$J$ on $[a,b]$ as follows, extend by zero elsewhere on $[0,1]$,
then by oddness. Put $u=(t-a)/(b-a)$ if $a>0$, and
$u=(t/b)^2$ otherwise. With $i=0,\ldots,8$ put
\begin{align*}
 p_i(t)&=t\,u^{i+4\mathbf 1_{a>0}}(1-u)^{8-i+4\mathbf1_{b<1}},\\
 J(t)&=\sum_{i=0}^8 c_i\frac{p_i(t)}{3\int_a^b t p_i(t)\,dt}.
\end{align*}
The nonnegative $c_i$ are the entries of the list
\texttt{prices} divided by $10^{16}$ in \texttt{windows.json}.
In particular $x_1=\sum_i c_i$. At each interior endpoint the
polynomial has a fourth-order zero, and at the origin it is
either odd polynomial or identically zero in a neighborhood.
We used the profile optimization of Section~\ref{sec:cert}
with these extra coefficients. For fixed profiles, maximizing
$A_1+x_1-(9v/5)E_J$ in the profile probabilities and $c_i$
is a linear program after introducing bounds on absolute values.

\subsection{Controlling the infinite sum}
Take $K,H,N$ from the profile data in each entry, using
\eqref{eq:sector} and~\eqref{eq:taper}. Put $m=\max(K,384)$
and $n=2m-1$. For odd $l$ through $n$ compute
$x_l=(2l+1)\int_a^b J(t) P_l(t)\,dt$. Write
$\mathcal L p=-((1-t^2)p')'$. With $r=1$ or $2$ define
\[
 U_r=\int_a^b(\mathcal L^r J)^2\,dt-
    \sum_{\substack{l\le n\\l\ \mathrm{odd}}}
        \frac{[l(l+1)]^{2r}x_l^2}{2l+1}.
\]
Integration by parts, using the endpoint zeros and the factor
$1-t^2$, gives Legendre coefficients $[l(l+1)]^r x_l$ for
$\mathcal L^r J$. At $0$ one can integrate on the full interval
using the odd extension. Bessel's inequality and
Cauchy--Schwarz give
\begin{equation}\label{eq:windows-tail}
 \sum_{l>n}|x_l|\le\sqrt{U_r}/(n+1)^{2r-1},
\end{equation}
since $(2l+1)/(l(l+1))^2=l^{-2}-(l+1)^{-2}$.
The series therefore represents $J$ uniformly by completeness,
continuity and $|P_l|\le1$.

The program \texttt{windows.py} first integrates the Legendre
polynomials using $(P_{l+1}-P_{l-1})'=(2l+1)P_l$ for $l\ge1$.
It then integrates their products with successive powers of $t$
by the recurrence for $tP_l$. It checks exact divisions in a
common integer scale. The second program \texttt{rodrigues.py}
uses the monomial expansion of $P_l$ and beta integrals instead.
For example, when $a>0$, let $T_j$ be the mean of
$(a+(b-a)u)^j$ in density proportional to $u^A(1-u)^B$, using
the two exponents of $p_i$. Integrating the derivative of
$u^{A+1}(1-u)^{B+1}t^j$ gives
\[
 (j+A+B+2)T_{j+1}=
 [b(A+1)+a(B+1)+j(a+b)]T_j-jabT_{j-1}.
\]
Use $T_0=1$ and discard the last term for $j=0$.
For $a=0$, the ratio of the moments of $p_i$ at powers
$j+2$ and $j$ is $b^2(j+2A+2)/(j+2A+2B+4)$.
The independent calculation uses Appendix~\ref{sec:reverse}
for the spherical part and $r=1$ in~\eqref{eq:windows-tail}.

\begin{proof}[Proof of Theorem~\ref{th:windows}]
For the first program define $B_1=d_1\widehat c_1+x_1$.
Let $E_0$ be the sum of $|d_l\widehat c_l+x_l|$ at odd
degrees from three through $n$, taking $d_l=0$ for $l>2K$,
plus~\eqref{eq:windows-tail} with $r=2$. The data give
the following outward comparisons.
\[
\begin{array}{cccccc}
 a& b& K&\text{pairs}& B_1\text{ lower}&E_0\text{ upper}\\ \hline
 0&0.40&177&15&0.6920501082&0.0000215236\\
 0.65&0.86&201&22&0.6920486653&0.0000047539\\
 0.70&0.89&181&23&0.6920410849&0.0000166836\\
 0.86&0.97&280&17&0.6920457225&0.0000042426\\
 0.97&1&402&27&0.6920247035&0.0000025380
\end{array}
\]
Each row satisfies $(B_1-\tau)/(1+(9/5)(E_0+\tau))>0.692020$,
with its own $\tau$ from~\eqref{eq:tau}.
Apply~\eqref{eq:windowlaw} to each interval separately.

For the grouped weights, use $M_J$ equal to an upper bound
on the Bernstein coefficients of $J(t)/t$ in the variable
$u$ on each of sixteen equal subintervals. Their degree is
the sum of the two exponents in $p_i$. On $[0,1]$ divide the
coefficient of $u^j(1-u)^{m-j}$ by $\binom mj$ in degree $m$.
Bisect four times using successive pairwise averages of the
coefficients. The basis is nonnegative and sums to one.
The second checker instead expands in powers and changes
the variable on each subinterval. The following bounds result
from~\eqref{eq:grouped}, replacing $A_1+x_1$ by $B_1-\tau$
and $E_J$ by $E_0+\tau$.
\[
\begin{array}{cccc}
 a& b&M_J&\text{positive grouped mass exceeds}\\ \hline
 0&0.40&0.0036210491&0.00643\\
 0.65&0.86&0.0019247144&0.02220\\
 0.70&0.89&0.0020386337&0.00995\\
 0.86&0.97&0.0019917959&0.02030\\
 0.97&1&0.0056009164&0.00384
\end{array}
\]
Here mass means the sum on the left of~\eqref{eq:grouped}.
The signed weights themselves need not form a probability law.
\end{proof}
\section{Menus with few distinct overlaps}\label{sec:overlap}

The next result is at the requested visibility. It imposes a
condition on the cross inner products, with no bound on the
number of measurement settings on either side. In this section
put $v=173/250$.

\begin{theorem}\label{th:over}
Suppose that among the nonzero numbers $u_i\cdot w_j$ there
are at most five distinct absolute values. Then the Werner
probabilities at $v$ admit a local model for this menu.
More generally, a matrix $M$ cannot witness a violation using
these directions if the restriction holds just on pairs with
$M_{ij}\ne0$.
\end{theorem}

\subsection{Polynomial tests for a signed functional}
Consider the functional $L$ of Section~\ref{sec:windows}. A
violation with at most five nodes must have four positive
nodes $s_0,\ldots,s_3$, one in the square of each of the
first four intervals of~\eqref{eq:windows}. There is at most
one extra node $s_4$, of either sign. We allow a zero weight
at this node to include the case of four nodes. We need no
lower bound on the spacings.

Use the $549$ pairs in \texttt{overlaps.json}. In the convention
of~\eqref{eq:sector} the stored heights are first multiplied
by $4096$, so they use no interpolation, with $N=256$, $H=128$.
We included the hemisphere, cosine boundaries of odd frequency
and their sign variants, coarsened profiles from
Section~\ref{sec:cert}, and additional responses fitted to short
lists of overlaps. For each pair $a$ take the filtered correlation
of Section~\ref{sec:round} with $K=128$ in~\eqref{eq:taper}.
Form a polynomial with its computed cross coefficients,
\[
 p_a=\sum_{j=0}^{K-1}d_{2j+1}\widehat c_{a,2j+1} r_j .
\]
The exact correlation is local. Applying~\eqref{eq:unifmom}
to the errors in~\eqref{eq:tau} gives
\begin{equation}\label{eq:overlaptest}
 |L(p_a)|<v+h\tau<V=185757336/2^{28}.
\end{equation}

\subsection{Positive mixtures}
Write $R=\sum_a w_a(p_a-V)$ with nonnegative weights, at
least one positive. Every such test has $L(R)<0$. We cover the
possible positions of the nodes by boxes. Each successful
comparison uses a mixture in \texttt{overlaps.json}. We require
strict inequalities throughout the indicated closed intervals,
so the tests also apply at both ends.

When all five weights are nonnegative, it suffices to find one
$R$ positive on all five intervals. If the extra node $z=s_4$
has negative weight $-b$, it suffices to find $R$ positive on
the first four and negative on the last. In each case this
would give $L(R)\ge0$.

Two more tests handle a negative node very close to positive
ones. The remaining positive nodes always require $R>0$ on
their intervals. The mixture may depend on the box and on each
of the cases below.
\begin{enumerate}
\item Pair $z$ with a positive node $x$ of weight $a$.
If $x\le z$ require $R'<0$ on the hull of both intervals,
and if $x\ge z$ require $R'>0$ there. For each possible
ordering require additionally $R(x)>0$ when $a\ge b$, or
$R(z)<0$ when $a\le b$. These conditions make
$aR(x)-bR(z)\ge0$ by cancellation of the common mass.
\item Group $z$ with two positive nodes $x,y$ of weights
$a,c$. Taylor expansion at $z$ gives
\begin{align*}
 aR(x)+cR(y)-bR(z)
 &= (a+c-b)R(z)+[a(x-z)+c(y-z)]R'(z)\\
 &\quad+\tfrac a2(x-z)^2R''(\xi)+\tfrac c2(y-z)^2R''(\eta),
\end{align*}
where both intermediate points lie in the hull of the three
intervals. Require $R''>0$ on the hull. Test all four signs
of the two coefficients of $R(z)$ and $R'(z)$, requiring
the corresponding signs on the entire interval for $z$.
Every pattern, including zeros assigned either sign, again
gives a nonnegative contribution.
\end{enumerate}

\subsection{Enclosing the ranges}
Write $x=\sin^2\theta$ for $0\le\theta\le\pi/2$.
The driver \texttt{overlaps.py} converts each
$p_a^{(r)}(x)/(r!128^r)$ to a cosine sum in $\theta$. For
$C_j=\binom{2j}j$ one has
\[
 P_m(\cos\phi)=4^{-m}\sum_{j=0}^m
 C_j C_{m-j}\exp\big(\mathrm i(m-2j)\phi\big)
\]
by factoring the Legendre generating function. For odd $m$ divide
the series by $\cos\phi$ by matching coefficients from the top,
then take $\phi=\pi/2-\theta$. Differentiation in $x$ uses
$\cos(2j\theta)=T_j(1-2x)$, with $T_j$ the Chebyshev polynomial.
In its derivative the coefficient of $\cos(2k\theta)$ is
$-4j$ for $0<k<j$ of opposite parity to $j$, and $-2j$ for
$k=0$ and $j$ odd. All other coefficients vanish.

For each sum of order $r=0,1,2$ the program floors its $K$
coefficients at scale $R_0=2^{42}$, giving integers $a_j$.
Write
\[
 F_i(\theta)=R_0^{-1}\sum_{j<K}j^i a_j\cos(2j\theta)
 \qquad (i=0,2),
\]
where $0^0=1$. The error in $F_0$ is at most $K/R_0$.
On $D=1024$ equal cells of $[0,\pi/2]$, enclose cosines
at the endpoints to $2\cdot2^{-46}$ by the half-angle method
of Section~\ref{sec:band}. The error is weighted by the absolute
coefficients of each sum.

For a desired sign $\epsilon\in\{1,-1\}$, it suffices to
bound $\epsilon F_0$ from below. The linear interpolant minus
a twice differentiable function on a cell is bounded above by
the positive part of the supremum of the second derivative
times the squared cell width divided by eight. Use
$F_0''=-4F_2$ in the angular variable. Thus it suffices to
charge both endpoints of the cell
\[
 \frac5{4D^2}\max(0,\sup(-\epsilon F_2)).
\]
The supremum here is bounded by the larger endpoint value plus
$5\sum_{j<K}j^4|a_j|/(4D^2R_0)$ by the same interpolation
argument and $\pi^2<10$. At each endpoint take the larger
charge from adjacent cells. Include the coefficient error once
and round lower bounds down at scale $2^{32}$. For order zero
include the signed constant $-\epsilon V$. Positive integer
mixtures of these endpoint bounds yield lower bounds by linear
interpolation on every cell.

\subsection{Finite verification}
The first four coordinates have covering index intervals
$[0,269]$, $[461,675]$, $[674,864]$, $[863,1024]$, and the
fifth is unrestricted. Both verifiers check these inclusions
using $s=(1-\cos(2\theta))/2$. Start each coordinate at
$[0,D]$ and intersect with these fixed ranges. A split
bisects all five original dyadic intervals and keeps every
child with positive intersection length in all coordinates.
Their closures cover the parent after clipping. A leaf has
one of the tests above.

More precisely, the two trees in \texttt{proof} treat a
nonnegative and a negative extra node respectively. Code zero
precedes the child lists in order of the five-bit number whose
bit $i$ selects the upper half for node $i$ (least significant
bit first). Code one is the direct test. Codes $2$ through $5$
pair the extra node with the node indexed by the code minus
two, using the orderings $x\le z$, $x\ge z$ when possible and
within each ordering first $a\ge b$, then $a\le b$.
Codes $6$ through $8$ select two consecutive positive nodes
starting at the code minus six, taking the signs of $R,R'$
in order $++,-+,+-,--$. Each comparison gives alternating
zero-based profile indices and positive integer weights.

The core \texttt{overlaps.cpp} checks every endpoint sum with
signed $128$-bit integers. It checks $\sum|a_j|<2^{51}$,
so even the sums with the second-frequency powers and cosine
factor fit. Each final endpoint entry has magnitude below
$2^{56}$. There are at most $18$ weights per mixture, each at
most $2^{39}$. The two trees visit $5813$ and $6453$ boxes
through depth six, checking $5566$ and $14667$ mixtures.

\subsection{Independent replay}
The second program \texttt{cones.py} uses Appendix~\ref{sec:reverse}
for the projections. It substitutes midpoints of the multiplier
intervals, checking widths at most $2^{-70}$. Before multiplication
by $h$ in~\eqref{eq:overlaptest} it adds $2^{-67}$ to $\tau$,
since the computed cross coefficients have absolute sum at most
$1+\tau$. It rounds the resulting threshold up to the $2^{-36}$
mesh.

The second computation generates symmetric Laurent series in
$z=\exp(2\mathrm i\theta)$ with $x=(2-z-z^{-1})/4$. It alternates
the Legendre recurrences for $P_{2j}(\sqrt{x})$ and $r_j(x)$,
differentiating the product by $x$ at each step. It checks
exact divisions, then floors the resulting cosine coefficients
at scale $2^{44}$. For the cosine table it uses the Taylor
series through degree $102$ at arguments of magnitude below
four. At scale $2^{200}$ the Machin series with $65$ terms
costs less than $1400$ units including its tails. The cosine
remainder costs less than one unit and Horner rounding at most
$\cosh(4)$ units. Thus the argument and evaluation errors fit
within two units after conversion to scale $2^{49}$.
The interpolation estimate uses $\pi^2/8<1.234$.

The program reconstructs the tree and exports each comparison
to \texttt{cones.cpp}. This verifier uses $2048$ cells and
bounds curvature \emph{after} combining the endpoint values
of $F_2$ in each mixture. It uses the larger of the two
mixed curvature bounds on each fine cell and subtracts the
corresponding charge from its smaller mixed endpoint value.
Here the sum of absolute cosine coefficients before division
is checked below $2^{54}$ and the endpoint and curvature
entries below $2^{61}$ in magnitude. The final multiplication
by $500\cdot2048^2$ uses a positive operand below $2^{94}$.

\begin{proof}[Proof of Theorem~\ref{th:over}]
The first four interval laws and the two complete trees
exclude every violating signed functional supported on at most
five nodes. Separation and the shared fair flip of Section~1
give the probability statement.
\end{proof}
\section{A bound uniform in the number of rows}\label{sec:length}
We next keep the number of columns small, allowing an arbitrary
number of rows and unrestricted vector dimension. For $n$ columns
write $K_{d,n}$ for the supremum of $Q_d(M)/C(M)$ in this setting.
Here $Q_d$ allows real unit vectors in dimension $d$. This is
different from $K_{\mathrm G}(n)$, which uses $n$ for the dimension.

\begin{theorem}\label{th:settings}
For every positive integer $d$,
\[
 K_{d,5}\le 125/88,\qquad K_{d,6}\le 50000/34601.
\]
In particular, at $v=173/250$ every finite projective menu using
at most six lines of directions on one side has a local model.
\end{theorem}

Here directions on the same line can be handled by one
measurement, with sign reversals when necessary. Equivalently,
align the directions and add the corresponding columns. The
vector score is preserved and every signing of the smaller
matrix lifts. Missing columns can be filled by repetition with
zero matrix coefficients. The result for rows follows by transposition.

Marseille Team Maths \cite[Propositions~13.1--13.2]{MTM}
prove $K_{d,4}=\sqrt{2}$ for $d\ge2$ and
$K_{d,5}\le1.43933537526$. We use their reduction to a probability
law satisfying finitely many absolute-value tests. The new
ingredient is one formula for the probabilities on the entire
set of correlation matrices at each size. We verify it by sums
of squares. There is no sampling of Gram matrices in this proof.

\subsection{The absolute-value tests}
Fix the $n$ unit column vectors $y_i$, write $G=(y_i\cdot y_j)$
and denote its off-diagonal variables by $x_{ij}$ for $i<j$.
Let $v$ be $0.704$ for $n=5$ and $0.692020$ for $n=6$.
It suffices to give probabilities $p_b$ on $b\in\{\pm1\}^n$
such that for every $a\in\R^n$
\begin{equation}\label{eq:zonotope}
 \sum_b p_b|a\cdot b|\ \ge\ v\sqrt{a^{\mathsf T}Ga}.
\end{equation}
Indeed for fixed column vectors the maximal score over the
row vectors is the sum of these square roots over the rows of
$M$. On the left the sum over the rows is at most $C(M)$.
Equivalently the zonotope $\sum_b p_b[-b,b]$ contains every
$v(u\cdot y_i)_{i=1}^n$ for $\|u\|=1$, by comparison of support
functions. Express such a point as $\sum_b p_b s_b b$, $|s_b|\le1$.
With shared $b$, the column outputs are $b_i$ and the row
response at $u$ has conditional mean $s_b$. As in Section~1 a
common fair flip and a reversal of one party produce the whole
Werner law.

On each cone cut out by the hyperplanes $a\cdot b=0$, the
left side of~\eqref{eq:zonotope} is linear. The right side is
subadditive and positively homogeneous. The cones are pointed
because the sign vectors span $\R^n$. It suffices to test the
extreme rays, which are intersections of $n-1$ independent
hyperplanes. Up to scaling, coordinate permutations and sign
changes, their representatives are
\begin{align*}
 n=5&:\quad 11000,\quad11110,\quad21111,\\
 n=6&:\quad 110000,\quad111100,\quad111111,\quad211110,\\
     &\phantom{:\quad}221111,\quad311111,\quad322111 .
\end{align*}
Each digit denotes one coordinate. To verify the lists, take
an integer normal to the $n-1$ sign vectors by signed minors.
Every minor is divisible by $2^{n-2}$, by subtracting the
first row from all subsequent rows. By Hadamard's inequality
the absolute entries after division are at most
$(n-1)^{(n-1)/2}/2^{n-2}<4$. The program \texttt{settings.py}
enumerates the nonincreasing primitive vectors with digits
$0$ to $3$ and retains exactly those whose orthogonal signs
have rank $n-1$. Independently, \texttt{zonotope.py} sends one
of the $n-1$ signs to all ones by coordinate reflections.
Normalize the others to have first coordinate one, subtract the
first row and divide by $-2$. Enumerate $n-2$ distinct nonzero
binary rows in the remaining $n-1$ positions and recover the
rays by maximal minors.

\subsection{An equivariant law}
Define a polynomial $P$ with constant term one as follows. Number
the pairs $i<j$ in lexicographic order starting from zero. For each
list of pair indices in \texttt{coefficients} of \texttt{five.json}
or \texttt{six.json}, use the corresponding monomial in the $x_{ij}$.
Include every distinct monomial obtained by permuting the $n$
vertices, once each, with the listed integer coefficient divided
by $D=10^{12}$. For a sign vector $b$, let $x^b$ have coordinates
$b_i b_j x_{ij}$. Put
\[
 W(x)=2^{-n}\sum_b P(x^b),\qquad
 p_b=\frac{P(x^b)}{2^n W(x)}.
\]
Permutations preserve $P$. Reflections $y_i\mapsto -y_i$ relabel
the corresponding sign, so the representative tests suffice
when required for every Gram matrix. The first test, indexed by
the zero vector, is $P(x)>0$. It ensures $W>0$. For each nonzero
representative $a$ use its recorded positive integer $r$ and
$t=\sqrt{a^{\mathsf T}Ga}/r$. The program checks $\sum_i a_i\le3r$,
so $0\le t\le3$. The required strict comparison becomes
\begin{equation}\label{eq:polytest}
 F_a=2^{-n}\sum_b |a\cdot b| P(x^b)-v r t W(x)>0.
\end{equation}
Use $F_0=P$ without the variable $t$.

\subsection{Squares of vector polynomials}
Each test comes with blocks of integers in the corresponding
\texttt{rows} list. For each block the first two entries are
$k,d'$ with $k+2d'\le5$. Let $z$ range over all monomials in
$x$ and, when present, $t$, of degree at most $d'$ with exponent
of $t$ at most one. Use increasing degree, then lexicographic
order on the sorted lists of variable indices, placing $t$ last.
Index a vector $V$ of tensors by $(i_1,\ldots,i_k,z)$, with
the tuple in lexicographic order and the monomial varying fastest.
Its entries are
\[
 V_{i_1,\ldots,i_k,z}=z\,y_{i_1}\otimes\cdots\otimes y_{i_k}.
\]
The empty tensor equals one. The two remaining lists specify a
matrix $U$ by columns of zero-based row indices and coefficients,
and a lower triangular matrix $B$ by its rows up to the diagonal.
Each block gives the nonnegative polynomial
\begin{equation}\label{eq:vectorSOS}
 D^{-2}\sum_j\left\|\sum_i (UB)_{ij}V_i\right\|^2 .
\end{equation}
Here $i$ runs through the combined labels of $V$. Multiply two
monomials and $k$ corresponding entries of $G$ to compute each
inner product. Substitute $t^2=a^{\mathsf T}Ga/r^2$ wherever
necessary.

Subtract all these polynomials from $F_a$. Average the resulting
difference over permutations fixing $a$, also reflecting
independently the vertices with $a_i=0$ for the nonzero tests.
This leaves $F_a$ unchanged and the subtracted squares nonnegative.
A monomial with odd incidence at a reflected vertex disappears.
For each remaining permutation orbit of monomials, let $e_O$ be
the sum of coefficients in that orbit, $j_O$ the common exponent
of $t$. Since $|x_{ij}|\le1$, the test follows if
\begin{equation}\label{eq:margin}
 e_{\{1\}}-\sum_{O\ne\{1\}}3^{j_O}|e_O|>0 .
\end{equation}
In particular, small rounding errors in a proposed polynomial
identity are permitted only after they have been bounded by
this calculation on the entire domain.

\subsection{Computation}
For discovery we optimized the coefficients over symmetric
polynomials and used semidefinite programming for the squares.
The tensor spaces can be split under permutations preserving
the test, and under permutations of tensor factors. This gave
the sparse columns of $U$. For each resulting positive matrix
we used a rounded triangular factor. Verification requires
neither the symmetry reduction used in the optimization nor
any assertion of optimality.

The primary check uses the characters of the independent signs.
The character of an edge product is indexed by the set of
odd-incidence vertices. The average defining $W$ keeps just the
empty character. For the other sum in~\eqref{eq:polytest}
use each character's inner product with $|a\cdot b|$.
One may fix $b_1=1$ because the integrands are unchanged by
simultaneous negation. The core \texttt{products.cpp} forms
inner products of rows of $UB$ and encodes successive exponents
in three bits each, enough for total degree at most five.
The second program averages directly over all $2^n$ signs.
It uses the length $rt$ as variable and the bound $rt\le\sum_i a_i$.
The core \texttt{vector\_squares.cpp} expands the squares column by
column, encoding variables by distinct primes through $53$.
The code of a monomial is at most $53^5<2^{32}$. Permutation
orbits are traversed by swaps of vertices with equal entries of $a$.

All entries of $B$ and $UB$ are checked to have absolute
value at most $2^{41}$. The entries of $U$ have magnitude at
most $32$. The first check forms $UB$ in signed $64$ bits
with at most $240$ summands. Both cores allow at most $1024$
blocks, each with at most $240$ squares and at most $4096$
tensor labels. Even a coefficient sum with all products of
the same sign is bounded by
$1024\cdot240\cdot4096^2\cdot2^{82}<2^{125}$.
The remaining computations use unbounded integers.
The lower bounds on~\eqref{eq:margin} are $22\cdot10^{-6}$ for
$n=5$ and $10^{-4}$ for $n=6$ in both calculations.
\begin{proof}[Proof of Theorem~\ref{th:settings}]
Each comparison in~\eqref{eq:margin} is strictly positive for
both sizes. Thus the law is well-defined and satisfies
\eqref{eq:zonotope} on all rays, proving the asserted bounds.
The strict margins for individual tests do not assert that the
reported constants are optimal.
\end{proof}

\begin{corollary}\label{cor:thick}
Fix $v=173/250$. Suppose that for $n$ lines through the origin
with unit representatives $y_j$, every direction $u$ of one
party has $\max_j|u\cdot y_j|\ge c$. Either of the two pairs
\[
 (n,c)=(5,0.98412),\qquad (6,0.999994)
\]
suffices for locality. The size of either menu is unrestricted.
\end{corollary}

\begin{proof}
Let $s=\vis$. Take $(b,p)=(0.704,0.035)$ or
$(0.692020,0.65)$ respectively. In either case
\[
 v^2-2pvbc+p^2b^2<(1-p)^2s^2 .
\]
Choose $y$ on a listed line, with sign such that $u\cdot y\ge c$.
Then $z=(vu-pby)/((1-p)s)$ is in the unit ball.
With probability $p$ use $y$ in the $n$-line law at visibility $b$.
Otherwise use $z$ in the spherical law at visibility $s$.
For a vector of norm less than one use its direction with
probability its norm and an independent fair bit otherwise,
always using the bit at zero. This gives the required mixture,
since $pby+(1-p)sz=vu$ and the means vanish in both parts.
\end{proof}
\section{Testing a fixed collection of responses against arbitrary signs}
\label{sec:templates}

Degree eleven already distinguishes the question of improving a
given model from the question of locality. Let $k_*$ have Legendre
multipliers, in increasing odd degrees from one to eleven,
\begin{equation}\label{eq:eleven}
 10^{-8}(100000000,-67987023,49052272,-25632610,9223060,-1777802)
\end{equation}
and zero elsewhere, with the convention in~\eqref{eq:poly}.
Write $T_* f=k_* * f$. Let $\mathcal F$ consist of both members
of each profile pair in Section~\ref{sec:cert} and both members
of each of the $92$ original pairs of \cite{MTMdata}.
The latter are given in \texttt{precursors.json} in the same
format, with $N=512$, $H=128$ and $r=0$ in~\eqref{eq:sector}.

Allow a rotation, a sign reversal and any pointwise rotation-equivariant
Markov kernel acting on a response in $\mathcal F$. Such a kernel
averages over a distribution of circles centered on the input,
including possibly the input and its antipode. Include the two
constant signs and allow probability mixtures. Write $\mathcal D$
for the resulting class of conditional means on Alice's side. Membership here is for
pointwise functions, including values on cell boundaries, since the
finite experiment can sample those points.

\begin{theorem}\label{th:fixed}
For every $f\in\mathcal D$ and every measurable $|g|\le1$,
\[
 \left|\iint k_*(x\cdot y) f(x)g(y)\,d\sigma(x)d\sigma(y)\right|
 \le \|T_* f\|_1 < 0.691990 .
\]
There are finite menus for which the table~\eqref{eq:joint} at
$173/250$ has no local representation with Alice's conditional
mean, at each hidden variable, the restriction of a member of
$\mathcal D$. Bob's response can be arbitrary.
\end{theorem}

In particular this test allows reweighting the original profiles
and changing the other party's responses completely. It does not
bound the unrestricted sign maximum for $k_*$. An implementation
that reveals extra private choices to Bob must still satisfy the
stated condition on Alice's means after conditioning on all shared
variables.

\begin{proof}
The supremum over Bob is exactly $\|T_*f\|_1$, by taking the sign
of $T_* f$. Circle averages commute with $T_*$ by the harmonic
identity preceding Lemma~\ref{lem:second}. They preserve $\sigma$
and contract $L^1$. Since $k_*$ is odd and the functional is convex,
it suffices to test the finite set $\mathcal F$.

\smallskip
\noindent\emph{The polynomial being evaluated.}
In polar coordinates put
\[
 G(\theta,\phi)=\sin\theta\, (T_*f)(\theta,\phi).
\]
This is a sum of products of the $13$ trigonometric basis functions
of even frequencies from $0$ through $12$ in $\theta$ and the
$23$ basis functions of frequencies from $0$ through $11$ in
$\phi$. The constant is counted once in each list. Indeed the
factors in $\theta$ are
\[
 V_{lm}(\theta)=\sin^{m+1}\theta\,P_l^{(m)}(\cos\theta).
\]
Expanding in complex exponentials gives only cosines for odd $m$
and only sines for even $m$. To obtain the coefficients, integrate
$V_{lm}$ from $0$ to $\arccos z$ and subtract half its integral
over $[0,\pi]$, for a boundary at height $z$. Apply the sector
weights and longitude integrals as in~\eqref{eq:hcoeff}.
For the corresponding cosine or sine longitude coefficient
multiply the result by
\[
 (2l+1)\lambda_l (2-\mathbf1_{m=0})\frac{(l-m)!}{(l+m)!}
\]
and by $V_{lm}$ at the output. This is the addition formula with
the normalization moved to the last step.

The program \texttt{templates.py} uses directed integer intervals
as in Section~\ref{sec:finite}. At nonnegative heights it evaluates
$\arccos z=\pi/2-\arcsin z$ with the arcsine series of
Appendix~\ref{sec:arith}, including the geometric remainder.
Multiple angles follow from $\cos\theta=z$ and
$\sin\theta=\sqrt{1-z^2}$. Parity covers negative heights.
Each of the $23\cdot13$ final coefficients is enclosed within
$2^{-40}$ of a dyadic number of denominator $2^{40}$. Denote the
resulting polynomial by $G_0$.

\smallskip
\noindent\emph{Between grid points.}
Use normalized uniform angle averages, with periods $\pi$ in
$\theta$ and $2\pi$ in $\phi$. Then
$\|T_*f\|_1=(\pi/2)\operatorname{avg}|G|$.
For a smooth periodic function $q$, the mean of $|q|$ is at most
the mean of its sampled absolute values on a uniform periodic grid
of step $d$ plus $(d^2/8)\operatorname{avg}|q''|$.
Indeed, on $[0,d]$ the absolute value of the linear interpolant
is bounded by the interpolant of the absolute values. The Dirichlet
Green function for $-d^2/dx^2$ is nonnegative and its integral in
$x$ at source $t$ is $t(d-t)/2\le d^2/8$. Applying it to the
interpolation error proves the claim after summation.

Apply this inequality in both variables to $G_0$, with
$d=\pi/2048$. Cauchy--Schwarz bounds the total correction by
\begin{equation}\label{eq:griderror}
 \frac{d^2}{8}\big(\|\partial_{\theta}^2G_0\|_2+
                         \|\partial_{\phi}^2G_0\|_2\big).
\end{equation}
In the second step one variable has already been sampled. Its
grid integrates the squared derivative exactly, since every
nonconstant frequency is strictly below the number of samples
per period. Both norms in~\eqref{eq:griderror} follow by
orthogonality. For a coefficient $c$ at frequencies $(a,b)$ in
$(\theta,\phi)$ the contributions to the squared norms are
$c^2(1+\mathbf1_{a=0})(1+\mathbf1_{b=0})/4$ times $a^4$ or $b^4$.
The symmetry $G_0(\theta,\phi+\pi)=-G_0(\pi-\theta,\phi)$
allows the second half of the longitude grid to be omitted in the
absolute average.

\smallskip
\noindent\emph{Grid arithmetic.}
Let $D$ be the sum of the absolute coefficients of $G_0$.
The program \texttt{grid.cpp} first contracts the longitude
factors, with trigonometric error at most $2^{-32}$, rounding
each of the $13$ outputs down to the $2^{-30}$ mesh.
The sum of errors is at most $e=D2^{-32}+13\cdot2^{-30}$.
The polar factors have error at most $2^{-27}$. The second dot
product and summation are exact, giving a total pointwise charge
of $e+(D+e)2^{-27}$. In integer units the first contraction uses
$23$ products bounded by $2^{77}$, in signed $128$ bits.
The intermediate vector has checked $\ell^1$ norm at most
$63\cdot 2^{30}$, so the second dot product fits in signed
$64$ bits and the sum of absolute values fits in signed $128$ bits.
Adding these errors, $299\cdot 2^{-40}$ and~\eqref{eq:griderror}
to the grid average and multiplying by $\pi/2$ gives the strict
bound stated above for every listed response.

\smallskip
\noindent\emph{An independent integration.}
The program \texttt{meridian.py} expands each power of
$z\cos\theta+\sqrt{1-z^2}\sin\theta\cos(\phi-\omega)$,
where $z,\omega$ are the coordinates being integrated out.
Even powers of the square root give polynomial integrals.
For odd powers expand all but one factor. With
$I_j=\int_0^h z^{2j}\sqrt{1-z^2}\,dz$, use
\[
 2I_0=\arcsin h+h\sqrt{1-h^2},\qquad
 (2j+2)I_j=(2j-1)I_{j-1}-h^{2j-1}(1-h^2)^{3/2}.
\]
Here $h$ is a nonnegative height. Evaluate the arcsine by
the half-angle arctangent of Appendix~\ref{sec:reverse}
with $112$ terms, enclosing all operations at scale $10^{38}$.
Use the exact longitude integrals and recover the $13$ polar
coefficients from $16$ equidistant points per period by
trigonometric orthogonality. The program checks each final
coefficient within two units at scale $2^{42}$.

Use the same longitude grid and its second derivative
charge. Trigonometric entries and also cosines divided by
$2\pi$ have error at most $2\cdot 2^{-46}$. Rounding after
longitude contraction costs $13\cdot2^{-32}$ in addition to
the input errors. In the polar variable \texttt{integral.cpp}
bisects the period. For each interval it evaluates the
midpoint with the cosine error and tests constancy of sign
using a derivative bound $L$ given by the sum of absolute
coefficients times their frequencies. Integrate the signed
polynomial by its trigonometric primitive, with the same
outward rounding for endpoint values. An undecided interval
of width $\pi/32768$ costs at most $4L/32768^2$ beyond the
absolute signed integral normalized by $\pi$, since the
oscillation is at most the width times $L$. This gives the
same strict comparison for both sets of responses.

\smallskip
\noindent\emph{Finite menus.}
Choose a finite measurable partition of the sphere into positive
area cells of chordal diameter at most $\delta=10^{-13}$.
For instance use Voronoi cells of a finite $\delta/2$-net of
distinct points, breaking ties by index. Take one node per cell,
use its area as weight and form~\eqref{eq:grid} with $k_*$ on
these menus. Put $B=78$, $B'=5148$. We have
$|k_*|\le B$ and $|k_*'|\le B'$ by~\eqref{eq:mu}.
The integral with coordinate vectors is one, so their score on
the finite rule is at least $1-2\delta(B+B')$.

Extend Bob's outputs constantly on each cell. Replacing Alice's
function by its value at the node costs at most $12N\delta$ in
$L^1$ for each original or modified response. Indeed its boundaries
lie in at most $6N$ circles, counting a meridian and two heights
per sector. The points within chordal distance $\delta$ of a circle
$u\cdot x=t$ lie in the band $|u\cdot x-t|\le\delta$ of mass at
most $\delta$. A shortest rotation moving a point to its node
moves every point by at most $\delta$. Thus the same estimate
holds for a rotation-equivariant average, by transporting its
conditional measure with this rotation and using that the average
preserves $\sigma$. Rotations and mixtures preserve the uniform
estimate with $N\le4096$.
Consequently the classical score with this restriction on Alice is
at most
\[
 0.691990+12\cdot4096\,\delta B+2\delta B'
 < \frac{173}{250}\big(1-2\delta(B+B')\big).
\]
Negating one side has no effect on this absolute comparison.
This proves the finite claim.
\end{proof}
\section{An exact restricted sign maximum}\label{sec:rotations}

The kernel $k_*$ from~\eqref{eq:eleven} also permits a test of
infinite families of responses. A half-turn means a rotation by
$\pi$ around an axis through the origin. Symmetry in this section
can hold almost everywhere.

\begin{theorem}\label{th:rotate}
Suppose the odd part of one of the two scalar responses in
$[-1,1]$ is invariant under a half-turn, or under rotation by
$2\pi/d$ with $d\ge7$ an odd integer. In this class the largest
absolute score of $k_*$ is
\[
 H=36280087644741/52428800000000<0.691990 .
\]
Hemispheres attain it.
\end{theorem}

Every even order of rotation implies half-turn symmetry.
The proof leaves in particular orders three and five untreated.
The theorem excludes a model on the full sphere with jointly
measurable responses of the indicated kinds at each hidden
variable, even if the pole and the party with the symmetry vary.
Indeed the score on the target correlation has magnitude $0.692$.
Here integration uses the whole sphere. An arbitrary finite list
of distinct settings can avoid orbit coincidences for a generic
axis, so restricting a symmetric function just to that list is
a different condition.

\subsection{Normalization on a hemisphere}
Take the odd parts, average the other response over the same
finite group, and use the axis as pole. These operations preserve
the score. A change of sign lets us consider an upper bound.
Write $f_m(z)$ for the Fourier coefficient of $f$ at longitude
frequency $m$, with $0\le z\le1$. For $m\ge0$ put
\[
 K_m(z,t)=\sum_{l\ge m}\lambda_l q_{lm}(z)q_{lm}(t),
\]
using the six multipliers in~\eqref{eq:eleven} and the factors
of Section~\ref{sec:cert}. The two hemispheres contribute equally
to each retained coefficient by oddness. The score is
\[
 \ip{f_0}{K_0 g_0}
 +2\operatorname{Re}\sum_{m=1}^{11}\ip{f_m}{K_m g_m}
\]
in complex $L^2([0,1],dz)$. Put $F=K_0 1$ and $H=\int_0^1 F$,
which gives the displayed rational score. Write $F(z)=z B(z^2)$.
We use $1\le B\le3$ on the unit interval.

Put $D=33/200$. The operator with kernel
$K_0-F\otimes F/H$ has norm at most $1-D$ after dividing its
kernel by $\sqrt{F(z)F(t)}$. We give the rational checks below.
It kills constants before this division. Denote by $\mathbb E$
the average over the two functions $s=f_0,g_0$ and the probability
law $F(z)\,dz/H$. For $c=\mathbb E s$ it follows that
\begin{equation}\label{eq:zonal}
 \ip{f_0}{K_0g_0}/H\le (1-D)\mathbb E s^2+Dc^2.
\end{equation}
Indeed the two separate weighted means $u,v$ contribute $uv$.
The rest is bounded by $(1-D)$ times the average of the two
weighted variances. Use $uv\le c^2\le(u^2+v^2)/2$.

\subsection{A circle inequality}
For a real function in $[-1,1]$ on the circle with mean $s$ and
Fourier coefficients $a_j$, put
\[
 R_j(s)=\frac{8}{\pi^2 j^2}
       \sin^2\left(\frac{j\pi(1-s)}2\right).
\]
For every $r\ge1$,
\begin{equation}\label{eq:circle}
 2\sum_{j=1}^r |a_j|^2\le\sum_{j=1}^r R_j(s).
\end{equation}
Here is the subordination argument. The endpoint means are
immediate. Otherwise $s+2\sum_{j\ge1}a_j w^j$ maps the open
unit disk into the vertical strip $|\operatorname{Re}z|<1$
by the Poisson formula. With $\alpha=\pi(1+s)/2$ a conformal
map onto this strip is
\[
 P(w)=s+\frac{2}{\pi\mathrm i}\log
 \frac{1-e^{-\mathrm i\alpha}w}{1-e^{\mathrm i\alpha}w},
\]
using the branch zero at $w=0$. The fractional linear map
has image a half-plane bounded by a line through zero, giving
the stated strip. Thus the series is $P(\omega(w))$ for an
analytic disk map fixing zero. Truncate $P-s$ at $r$. Composing
this polynomial with $\omega$ leaves the desired first $r$
coefficients unchanged. Its mean square on any inner circle
after composition is bounded by the boundary mean square before
composition. To see this, take the harmonic extension of the
boundary square modulus. It majorizes the square modulus inside,
and after composition its mean is still its value at zero.
Expanding the logarithm and taking the radius up to one gives
\eqref{eq:circle}. This is the coefficient inequality of
Rogosinski \cite{Rogosinski} in the case needed here.

\subsection{Half-turn symmetry}
Only even $m$ remain. Apply~\eqref{eq:circle} on each latitude
to the function of twice the longitude. Use positive
$h_1(z)\ge\cdots\ge h_5(z)$ such that
\begin{equation}\label{eq:bandspec}
 \left\|(F h_j)^{-1/2}K_{2j}(F h_j)^{-1/2}\right\|\le1
 \qquad (1\le j\le5).
\end{equation}
The positive functions act by multiplication. Cauchy--Schwarz
followed by summation by parts bounds the score divided by $H$ by
\[
 (1-D)\mathbb E s^2+Dc^2+
 \mathbb E\sum_{j=1}^5 h_j(z)R_j(s).
\]
Changing both signs permits $c\ge0$. For $a\le c\le b$
and $L\ge0$ an upper bound is therefore
\begin{align}
 &\max_{x\in\{a,b\}}(Dx^2-Lx)\nonumber\\
 &\quad +\frac1H\int_0^1 F(z)\max_{0\le s\le1}
 \left((1-D)s^2+Ls+\sum_{j=1}^5 h_j(z)R_j(s)\right)dz .
 \label{eq:halfprice}
\end{align}
We used convexity in $c$ and evenness of the $R_j$ in $s$.

The first four choices of $h$ in \texttt{rotations.json} are
constant on eight consecutive height intervals of equal length.
Divide each integer by $10^5$. The last choice is the constant
list $(1.228,1.168,0.732,0.304,0.067)$. With the indicated $L$
the checker gives these upper bounds on~\eqref{eq:halfprice}.
\[
\begin{array}{cccc}
a&b&L&\text{bound}\\ \hline
0&0.54&0&0.980912\\
0.54&0.68&0.17&0.994660\\
0.68&0.79&D(a+b)&0.998419\\
0.79&0.84&D(a+b)&0.997814\\
0.84&1&D(a+b)&1
\end{array}
\]
The scalar test in each bin uses $s=k/2048$ with cosines
enclosed by the half-angle calculation of Section~\ref{sec:finite}.
It rounds each $R_j$ up at scale $10^{15}$. A second derivative
bound of $2+4\sum h_j$ gives the linear interpolation error
after division by $8\cdot2048^2$. For the final row, treat
the last mesh cell separately using $R_j\le2(1-s)^2$.
The quadratic upper bound is then largest at $s=1$ on this
cell. Heights require only the exact integral of $F$ per bin.

\subsection{Odd orders at least seven}
At most one nonconstant positive frequency $m$ survives.
For $m=7,9,11$ we have $|K_m|\le331/500$ on the entire square.
For each function write $s$ for its mean at a latitude and put
$y=1-|s|$. Using the circle inequality on the function of $m$
times the longitude gives
\[
 |f_m|\le \Phi(y)=\frac2\pi\sin(\pi y/2)
\]
and likewise for $g_m$. With $k=0.82$, the layer-cake formula
and Cauchy--Schwarz give
\begin{equation}\label{eq:layers}
 \left(\int_0^1 \Phi(y)\,dz\right)^2
 \le \int_0^1 \frac{\cos^2(\pi t/2)}{1-kt}\,dt
       \int_0^1 z(2y-ky^2)\,dz .
\end{equation}
Indeed for $l(t)=|\{z:y(z)>t\}|$ the unsquared left integral is
$\int_0^1 l(t)\cos(\pi t/2)\,dt$. Also
$\int_{y>t}z\,dz\ge l(t)^2/2$ by placing the set against zero.
The first factor on the right is at most $0.709$, by bounding
the numerator at left endpoints and the denominator at right
endpoints on $512$ equal cells.

In~\eqref{eq:zonal} one may replace the common squared mean
by the average of the two separate squared means, and take
absolute values inside each mean. The resulting loss from $H$
for each function, before averaging, is at least
\[
 \int F(2y-(1-D)y^2)-\frac D H\left(\int F y\right)^2
 \ \ge\ 0.95\int z(2y-ky^2),
\]
where integrals without limits are over $[0,1]$ in $z$.
For the last inequality put $G=(1+D)F-0.95(2-k)z$.
Use $F\ge0.95z$ and $y\ge y^2$, then apply Cauchy--Schwarz
with $D\int F^2/G<H$. The checker bounds this ratio divided
by $H$ by $0.794$ using the substitution $x=z^2$ and Bernstein
bounds for $B$ on $512$ equal cells, with positive denominator
after cancellation. Since $2(331/500)\cdot0.709<0.95$,
\eqref{eq:layers} and $2uv\le u^2+v^2$ pay for the nonconstant
term. This proves the upper bound also in this case.

\subsection{Rational operator checks}
Here are details for \texttt{rotations.py}. For the odd orders,
write $K_m^2$ as a polynomial in $z^2,t^2$. The tensor product
Bernstein coefficients of $(331/500)^2-K_m^2$ in bidegree
$(11,11)$ are nonnegative after at most one bisection.
In degree $d$ the Bernstein coefficients of $\sum_j a_j t^j$
on $[0,1]$ are $\sum_{j\le i}a_j\binom ij/\binom dj$.
Apply this first in one variable and then in the other.

For even $m$, use the functions
$r_l(z)=(1-z^2)^{m/2}P_l^{(m)}(z)$ for $l\ge m$ in the six
odd degrees. Their coefficient matrix $A$ for $K_m$ is diagonal
with entries $(2l+1)\lambda_l(l-m)!/(l+m)!$. For $m=0$
subtract $ww^{\mathsf T}/H$, where $w=A\int r(z)\,dz$ and
$r(z)$ is the column of the $r_l$. We want norm at most
$\rho=1-D$ in this case and $\rho=1$ otherwise. Put $h=1$ for
$m=0$ and $h=h_{m/2}$ otherwise.

We bound the Gram matrix $\int rr^{\mathsf T}/(Fh)$ from above
in positive semidefinite order. Each $r_l/z$ is a polynomial
in $x=z^2$. In this variable the measure for the two factors
$r_l/z$ is $dx/(2Bh)$. Bernstein coefficients certify
$1\le B\le3$. Replace $1/B$ by the polynomial upper bound
\[
 2^{-24}+\tfrac12\sum_{j=0}^{23}(1-B/2)^j
\]
and integrate exactly per bin. Floor the matrix entries
at scale $10^{30}$ and add the dimension in units of that scale
to the diagonal, covering the operator norm of the floor error.
For the resulting matrix $Q$ the code checks positive definiteness
of $Q$ and $\rho Q\pm QAQ$ by rational elimination.
Thus $\|Q^{1/2}AQ^{1/2}\|\le\rho$. The map with columns
$r_l/\sqrt{Fh}$ composed with $Q^{-1/2}$ is a contraction
by the Gram bound. This proves the required operator estimates
and completes the proof of Theorem~\ref{th:rotate}.
\subsection{A cubic test requiring symmetry only in two degrees}
A different kernel allows a shorter test with a larger margin.
Marseille Team Maths \cite[Theorem~1.3]{MTM} study hemisphere
optimality for $t-ct^3$ on unrestricted signs. Here we take
$c=10/9$ in dimension three and restrict only the low harmonics
of one response. For a related longitude estimate on degree
three see \cite[Appendix~B]{Singh}.

For a bounded response $f$ define
\[
 \delta(f)=\min_R\left\|
 (\Pi_1-\tfrac47\Pi_3)\frac{f-f\circ R}{2}\right\|_2 ,
\]
where the minimum is over all half-turns. Only finitely many
harmonic coefficients enter, continuously in the rotation.

\begin{theorem}\label{th:cubic}
For $k(t)=9t-10t^3$ and all $|f|,|g|\le1$,
\[
 |\ip{f}{k*g}|\le \frac{11}{16}+\min(\delta(f),\delta(g)).
\]
The constant is attained by hemispheres. Consequently every
jointly measurable model on the full sphere at $173/250$ must have
$\E\min(\delta(f),\delta(g))\ge9/2000$ on its conditional means.
\end{theorem}

\begin{proof}
Here $k=3P_1-4P_3$, so convolution is $\Pi_1-4\Pi_3/7$.
First assume a common half-turn symmetry and take the odd parts.
The only nonnegative longitude orders in the score are zero
and two. In the notation used above the two kernels now read
\begin{align*}
 K_0(z,t)&=3zt-4P_3(z)P_3(t),\\
 K_2(z,t)&=-\tfrac{15}{2} z(1-z^2)t(1-t^2).
\end{align*}
The new weight is $F=K_0 1=z(3+5z^2)/4$ with integral $11/16$.
The operator $F^{-1/2}K_0F^{-1/2}$ has rank two, with eigenvalue
one on $\sqrt F$. Its trace and the norm at order two are
\begin{align*}
 \int_0^1\frac{3z^2-4P_3(z)^2}{F(z)}\,dz
 &=13-\tfrac{66}5\log(8/3)\in(0,1),\\
 \frac{15}2\int_0^1\frac{z^2(1-z^2)^2}{F(z)}\,dz
 &=\tfrac{192}{25}\log(8/3)-\tfrac{63}{10}<\pi^2/8 .
\end{align*}
Both evaluations follow by the substitution $x=z^2$.
For example $0.98082<\log(8/3)<0.98084$ follows from the
first nine terms of $2\operatorname{arctanh}(5/11)$ with a
geometric tail, and $\pi>3.141$ suffices. Hence the zonal
operator has norm one. Also
$2|f_2|^2\le (8/\pi^2)(1-f_0^2)$ by~\eqref{eq:circle}
and $\sin(\pi s/2)\ge s$ on $[0,1]$. The sum of the two
score bounds is therefore at most $\int F$ by Cauchy--Schwarz.

For arbitrary $f$, replace it by $(f+f\circ R)/2$ for a
minimizing half-turn. The omitted term costs at most
$\delta(f)$ by $\|g\|_2\le1$. We may average $g$ under the same
half-turn in the remaining term. Symmetry between the two sides
proves the inequality. The coordinate score is one. Taking the
expectation over hidden variables gives the last assertion
since $173/250-11/16=9/2000$.
\end{proof}

In particular $\delta(f)=0$ whenever the first and third
harmonic projections share a half-turn symmetry. Invariance of
$f$ under a rotation of finite order at least four also suffices,
since only the zonal components can then survive in these two
degrees. This includes order five for the cubic test.

The defect estimate also gives a probability bound. Choose
the pole along the first harmonic of $f$ (arbitrarily if it
vanishes). Its half-turn fixes this harmonic, so
$\delta(f)\le(4/7)\|\Pi_3 f\|_2\le4/7$. Consequently any such
model has probability at least $63/8000$ of a hidden variable
at which \emph{neither} party's first and third harmonics share
a half-turn. Indeed $(9/2000)/(4/7)=63/8000$.
\section{A refinement of the dyadic rotation bound}\label{sec:axes}
We now bound the classical value of a different kernel. We retain
two estimates from Pokutta's proof \cite{Dyadic} and change the
passage from a cap of axes to the whole sphere. We use
a positive density of higher degree than the quadrature.
A spherical Poisson equation and a polynomial primitive
control the resulting integration errors.

\begin{theorem}\label{th:lower}
Using the two estimates from \cite{Dyadic} specified below, we have
\[
 \vc<\capvis,\qquad \KG>\lowerKG.
\]
\end{theorem}

\subsection{The inputs from the sixteen rotations}
Use $I=\{3,5,\ldots,21\}$. The constants $c_l$ here denote the
ten signed numbers in the first line of \texttt{rows142.txt} of
\cite{Dyadic}, after division by $10^{15}$. In order, their
numerators are
\[
\begin{array}{rrr}
-677120330488512&483849243727984&-249662042304690\\
85138888812188&-7551814167267&-9832431134753\\
4823648804361&-1709154049270&2285278736\\
-1344034909000&&
\end{array}
\]
Put $m(g)=\sqrt3\int xg(x)\,d\sigma(x)$. Thus
$\Pi_1g(x)=\sqrt3\,x\cdot m(g)$. Let $Q_u$ be the probability
rule with pole $u$ using order-$70$ Gauss--Legendre heights and
uniform longitude, exact through degree $139$. Write $r_{70}$ for
the largest root of $P_{70}$, $\rho=0.898$ and
$\kappa=(1-\rho)/r_{70}^2$.

For odd signs $f,g$ of odd polynomials of degree at most $21$,
we use the following results.
\begin{enumerate}
\item If $\|(m(f)+m(g))/2\|\le0.584$, then
\[
 \left\langle f,\Pi_1 g+0.999937\sum_{l\in I}c_l\Pi_l g\right\rangle
 <0.691273.
\]
This is the small first moment estimate of \cite{Dyadic}.
\item Write $m(g)=r e$ with $\|e\|=1$. If $r>0.584$, $t=e\cdot u$ and
$|t|\ge h=0.996494$, then
\begin{equation}\label{eq:cap}
 \left|Q_u[fS_u]\right|\le G=0.692350000006,\qquad
 S_u(x)=\sqrt3\,r\, x\cdot(\rho e+\kappa t u)
              +\sum_{l\in I}c_l\Pi_l g(x).
\end{equation}
This is the cap estimate of \cite{Dyadic}, equations (5)--(6),
with its meridian error. Its proof uses the two discrete searches
in that work.
\end{enumerate}
Ties may be resolved oddly. Null sets for $\sigma$ do not change
integrated scores. The discrete estimate already allows all
choices of the first sign at the sampled points.

\subsection{A density on the rotation axes}
Use the $257$ signed integers $b_i$ in \texttt{axes.json},
indexed from zero. Set
\[
 B(t)=\sum_{i=0}^{256}(4i+1)b_i P_{2i}(t),\qquad
 A(t)=\frac{B(t)^2}{\sum_i(4i+1)b_i^2},\qquad L=1024 .
\]
Let $a_l=\int_{-1}^1 A(t)P_l(t)\,dt/2$ and
$\mu=(1+2a_2)/3$, the second moment of this density.
In particular $a_0=1$. We have $a_l=0$ for odd $l$ or $l>L$.
Let $q_l$ be the expectation of $P_l$ in the normalized
order-$70$ Gauss rule, so $q_0=1$ and $q_1=\cdots=q_{139}=0$.

We use the rational numbers
\[
 z_0=0.9994182859735758,\qquad
 b=(1-\rho)/z_0^2,\qquad
 \beta=\rho+b\mu .
\]
They satisfy $|\kappa-b|<10^{-14}$ and $\beta>1$.
The first claim follows by bracketing $r_{70}$ between
$z_0\pm2\cdot10^{-16}$. At the left endpoint $P_0,\ldots,P_{69}$
are positive and $P_{70}$ is negative. At the right endpoint
all are positive. Interlacing and the Legendre recurrence
give the check.

For the sign optimization use the field
\[
 F=\beta\Pi_1g+\sum_{l\in I}c_l\Pi_l g.
\]
The proposed kernel has multipliers $1,c_l/\beta$ in the indicated
degrees, zero elsewhere. Denote its classical value by $M$.
To bound $M$ it suffices to consider the polynomial signs above.
For a positive score, first optimize $f$ and then $g$ by taking
the respective signs of the convolution fields. Both fields are
nonzero odd polynomials. If both first moments have norm at most
$0.584$, the first cited estimate and Bessel's inequality give
an upper bound
\[
 0.691273+\max_{l\in I}|c_l(1/\beta-0.999937)|<0.692 .
\]
Otherwise, exchanging the two parties if needed, assume
$r=\|m(g)\|>0.584$. Keep this $g$ and take $f=\sgn F$.
It suffices to bound $\|F\|_1/\beta$.

Sample $u$ with density $A(e\cdot u)$ relative to $\sigma$.
Let $S'_u$ be $S_u$ with $\kappa$ replaced by $b$.
For every $u$ the rule $Q_u$ integrates $(S'_u)^2$ exactly.
Since $r\le\sqrt3/2$ by integrating $\sqrt3|e\cdot x|$,
Bessel's inequality and $\max|c_l|<0.678$ give
\[
 \|S'_u\|_2^2
 \le(\rho+b)^2 r^2+0.678^2(1-r^2)<0.94^2 .
\]
The replacement error on the cap is at most $10^{-14}$ by
the same exactness on the square of the difference.
The cap estimate and the bound on its complement imply
\begin{equation}\label{eq:average}
 \E_u Q_u[fS'_u]\le G+10^{-14}+\tfrac14\int_0^h A(t)\,dt .
\end{equation}

\subsection{Two polynomials describing the integration error}
Given $u$, sample $x$ from $Q_u$. Write $z=e\cdot x$.
The density of $x$ with respect to $\sigma$ is
\[
 p(z)=1+\sum_{l=140}^L(2l+1)a_l q_l P_l(z).
\]
Indeed $Q_u$ multiplies the degree-$l$ harmonics by $q_l$
when considered as an averaging operator. Equivalently,
$\E P_l(e\cdot x)=a_l q_l$ by averaging on circles. These
moments determine the rotation-invariant law about $e$ by
polynomial approximation, including at the poles.

Weight this joint law by $(e\cdot u)(u\cdot x)$ before taking
its $x$ marginal. As a signed density the result is
$\mu z p(z)+H(z)$, where $H=\sum H_lP_l$ and
\begin{align}
 H_l&=\frac{(l a_{l-1}+(l+1)a_{l+1})(l q_{l-1}+(l+1)q_{l+1})}{2l+1}
 \nonumber\\
 &\quad-\mu\big(l a_{l-1}q_{l-1}+(l+1)a_{l+1}q_{l+1}\big).
 \label{eq:tilt}
\end{align}
Only odd $139\le l\le L+1$ can contribute. In fact the two
weighted averages replace $P_l(t)$ by $tP_l(t)$ separately in
the two moment calculations. The Legendre recurrence gives
the first term, and the same recurrence gives the coefficients
of $\mu z p$. At degree one the two terms agree by the choice
of $\mu$. We conclude that
\begin{equation}\label{eq:density}
 \E_u Q_u[fS'_u]=\int p(z)|F(x)|\,d\sigma(x)
                 +\sqrt3\,br\int f(x)H(z)\,d\sigma(x).
\end{equation}

Set $\Psi(z)=\sum_l H_l(P_{l+1}(z)-P_{l-1}(z))/(2l+1)$.
This is an antiderivative of $H$ vanishing at both ends.
On almost every meridian $f$ changes sign at most $21$ times.
Indeed the restriction of $F$ to a full great circle is a
trigonometric polynomial of degree at most $21$, odd under
the antipodal map. Each interior zero on a meridian has its
antipodal mate on the other half. A nonzero trigonometric
polynomial of that degree has at most $42$ zeros in a period.
Identically zero restrictions occur on a set of longitudes
of measure zero, since a nonzero spherical polynomial has a
null zero set. Integrating $fH$ against $dz/2$ on each meridian
now gives
\begin{equation}\label{eq:primitive}
 \left|\int f H\,d\sigma\right|\le21\|\Psi\|_\infty .
\end{equation}

\subsection{A local bound for the density error}
Write $\Delta_S$ for the spherical Laplacian. Define
\[
 \Phi(z)=\sum_{l=140}^L\frac{(2l+1)a_lq_l}{l(l+1)}P_l(z),
 \qquad p-1=-\Delta_S\Phi .
\]
The largest positive values of $\Phi$ are concentrated near
the poles. A bound by one global maximum would lose much of
the benefit of averaging over the axes. We use a step function
$R$ majorizing $\Phi$. For $D=4096$ let
$\theta_i=i\pi/(2D)$ and $\theta=\arccos|z|$. On
$[\theta_i,\theta_{i+1}]$ take constants $R_i\ge0$
nonincreasing with $i$, using the larger at a shared endpoint.
Put
\[
 J_R=\sum_{i=1}^{D-1}(R_{i-1}-R_i)\sin\theta_i .
\]

We have $\|\Delta_S F\|_2\le12$ and
$\|\nabla_S F\|_\infty\le10$. For the first inequality, use
$2\beta<2.01$, $\max l(l+1)|c_l|<14.52$ over $I$ and
\[
 2.01^2 r^2+14.52^2(1-r^2)<144.
\]
For the second, the squared norm of directional derivative
evaluation in degree $l$ is $(2l+1)l(l+1)/2$ for a unit tangent.
This follows from rotational symmetry and the Dirichlet
integral used in~\eqref{eq:noise}. Weight these bounds by
$\beta^2,c_l^2$ respectively. Their sum is below $100$ and
$\|g\|_2\le1$.

These estimates give
\begin{equation}\label{eq:major}
 \int(p-1)|F|\,d\sigma\ge
 -12(\|R\|_2+\|\Phi\|_2)-10J_R .
\end{equation}
To see this, put $V=\sqrt{F^2+\epsilon^2}$ for $\epsilon>0$.
Then $\Delta_S V\ge-|\Delta_S F|$ by convexity, and
$\|\nabla_S V\|_\infty\le10$. Integrating by parts gives
\[
 \int(p-1)V\,d\sigma
 =\int(R-\Phi)\Delta_S V\,d\sigma-\int R\Delta_S V\,d\sigma .
\]
The first term is bounded below by $-12\|R-\Phi\|_2$.
Write $R$ as a constant plus the sum of its jumps times the
indicators of the corresponding pairs of polar caps.
For a pair of caps of angular radius $\theta_i$, the divergence
theorem bounds the integral of $\Delta_S V$ in absolute value
by $10\sin\theta_i$. The two boundary lengths sum to
$4\pi\sin\theta_i$, and area measure is normalized.
Now let $\epsilon$ decrease to zero. This proves~\eqref{eq:major}.

\subsection{Numerical certificate}\label{sec:axcert}
For each angular cell, bound the supremum of $\Phi$ there,
replace negative upper bounds by zero, then take the maximum
of these bounds over the cell and all cells of greater index.
Round upwards at scale $10^{19}$ to obtain $R_i$.
Use $\sum_i R_i^2(\cos\theta_i-\cos\theta_{i+1})$ for
$\|R\|_2^2$, and Legendre orthogonality for $\|\Phi\|_2$.
The computations give the following upper bounds.
\[
\begin{array}{lr}
 1-\mu & 0.000665511417\\
 \int_0^h A(t)\,dt & 0.00000006969\\
 \|\Phi\|_2 & 0.00000003161\\
 \|R\|_2 & 0.00000003003\\
 J_R & 0.00000006742\\
 \|\Psi\|_\infty & 0.00000105109
\end{array}
\]
We chose the coefficients numerically by varying the square
root polynomial to reduce the bound below. Only the final
integers are used in the proof.

Here are details of the two checks.
The first, \texttt{axes.py}, integrates even monomials in
$B^2P_l$ exactly. For the Gauss moments, use the identity
$P_{70}=0$ at all the nodes. Thus the moments of even monomials
through degree $68$, equal to $1/(2j+1)$ at degree $2j$,
determine all the others by a rational linear recurrence.
Direct expansion now gives $q_l$ through $L+2$.

The program floors $q_l$ at scale $10^{44}$. It uses the same
scale for the coefficients of $\Phi$, for $H_l/(2l+1)$, and
for the cosine coefficients in the expansion used in
Section~\ref{sec:overlap}. The other inputs here are exact.
Each Legendre coefficient of $\Phi$ or $\Psi$ errs by at
most eight units, since $|a_l|,|q_l|,\mu\le1$ and each coefficient
of $\Psi$ uses at most two of its defining terms. Half-angle
cosines are computed at scale $10^{88}$ and then floored at
scale $10^{44}$. Each refinement multiplies the previous
absolute error by at most $2048$ and adds at most one unit
in the finer scale. Indeed the smallest new positive cosine
is at least $2/8192$ by concavity of sine. Twelve refinements
suffice, so the final cosines are accurate within two units.

For a cosine sum $\sum u_j\cos(2j\theta)$ use the endpoint
values and the absolute values of its second derivative.
For clarity, with $c=5/(4D^2)$ add
\[
 c\left(\max_{\text{endpoints}}\left|\sum j^2u_j\cos(2j\theta)\right|
 +c\sum j^4|u_j|\right)
\]
to the larger endpoint, or to the larger absolute endpoint for
$\Psi$. This is the interpolation bound of
Section~\ref{sec:overlap}. The code checks $\sum|u_j|<1$.
It adds $10^{-32}$ to each upper bound, covering the floors,
trigonometric errors and their contribution to the second
derivative. Indeed there are fewer than $1100$ coefficients,
all frequencies are below $1100$, and multiplying the uniform
coefficient error by $1100^2$ still fits this allowance.
Use the same allowance on the norm of $\Phi$.

The second check, \texttt{potential.py}, works in Legendre
coordinates. For the moments $q_l$ generate $P_l$ by the
three-term recurrence, deleting terms of degree $70$ at every
multiplication by $t$. This changes no evaluation at any Gauss
point. Its constant coefficient is the desired average.
For the density moments, generate $P_lB$ as
in~\eqref{eq:filterrec}, retaining indices up to
$\min(512+l,1536-l)$. Compute the mass up to $h$ by integrating
the resulting Legendre expansion of $A$.

Here the scale is $2^{156}$. The recurrence error argument of
Appendix~\ref{sec:reverse} gives error below $2^{-120}$ in
each moment. Indeed each local residual is bounded by
$1600\cdot2^{-156}$ pointwise at the nodes, or everywhere
when computing the full product before truncation.
There are at most $1026$ steps. The normalization for the
products divides their error by at least $\|B\|_2\ge1$.
These moment errors give coefficient errors below $2^{-114}$
for $\Phi,\Psi$ by~\eqref{eq:tilt}.
Direct evaluation uses the scalar Legendre recurrence on
cosines computed by the Taylor series through degree $120$.
Machin's formula with $100$ terms per arctangent and the
cosine evaluation cost at most $2500$ units in total.
The argument error contributes at most $1100^2$ times this
amount per Legendre value by the derivative bound.
To bound the second angular derivative use
$zP_l'(z)-l(l+1)P_l(z)$, expanding $P_l'$ by
$P_{j+1}'-P_{j-1}'=(2j+1)P_j$.
A fourth derivative bound is the sum of absolute Legendre
coefficients weighted by $l^4$, by the cosine expansion of
$P_l$ with nonnegative coefficients summing to one.
The interpolation allowance uses $0.309/D^2$ in place of
$\pi^2/(32D^2)$. The program rounds the envelope upwards at
scale $10^{18}$ and adds $10^{-26}$ to the polynomial bounds.
This covers the input and recurrence errors, since the
coefficient norms for the polynomials and their computed
second derivatives are checked below $1$ and $2^{24}$,
respectively. In particular the two checks may choose slightly
different majorants.

\begin{proof}[Proof of Theorem~\ref{th:lower}]
Combining~\eqref{eq:average}, \eqref{eq:density},
\eqref{eq:primitive} and~\eqref{eq:major}, we obtain
\begin{align*}
 \epsilon&=10^{-14}+\tfrac14\int_0^h A
       +12(\|R\|_2+\|\Phi\|_2)+10J_R
       +\tfrac{63}2 b\|\Psi\|_\infty,\\
 M&\le\max\left\{0.692,\,(G+\epsilon)/\beta\right\}<\capvis .
\end{align*}
The table gives this strict comparison already using
$b<0.102119$ and $\beta>1.000050812$.

For completeness we give a finite matrix and
an upper bound on all its sign scores. Let $n$ be an even integer
at least $12$ and use the $n^2$ weighted vectors $x_i$ of the
half rule described after Theorem~\ref{th:band}, with weights
$w_i$. Normalize the square of
$\sum_{j=0}^{n-1}(2j+1)(n-j)P_j$ to mass one, calling the
result $T_n$ with multipliers $d_l$. By the Legendre recurrence,
\[
 1-d_1=\frac{\sum_{j=0}^{n-1}(j+1)}
 {\sum_{j=0}^{n-1}(2j+1)(n-j)^2}=\frac3{n^2+n+1}.
\]
Use $\lambda_1=1$ and $\lambda_l=c_l/\beta$ on $I$. Take
\[
 H_{ij}=w_iw_j\sum_{l\in\{1\}\cup I}
  (2l+1)\lambda_l d_l^2 P_l(x_i\cdot x_j).
\]
For any signs $a_i$ the function
$\sum_i w_i a_i(T_n(x_i\cdot x)-T_n(-x_i\cdot x))/2$
is bounded by one by positivity and exactness on the even part.
Its degree-$l$ coefficients for odd $l$ are the signed rule
coefficients times $d_l$. The addition formula thus bounds the
absolute sign score of $H$ by $M$, since bounded scalar responses
give no larger supremum than signs. On the other hand the coordinate
vectors have score $d_1^2$ by exactness through degree $22$.
Taking $n\to\infty$ gives $\vc\le M$. Rational comparison gives
\[
 \frac{d_1^2}{\capvis}>\lowerKG
 \qquad(n=20000000).
\]
There are also smaller finite comparisons. At $n=340$ the ratio
is above $1.444344$, and at $n=680$ it is above $1.4444$.
In the latter case
\[
 Q=\frac{214441234084}{214444012561},\qquad
 C(H)\le M<\capvis<0.692329\,Q .
\]
The test thus gives a violation at $0.692329$. It does not
establish one at $173/250$.
\end{proof}

The program \texttt{witness.py} evaluates entries and
directions of the two smaller matrices without constructing
a dense array. Index the positive heights in increasing order
starting at zero, and take longitude $j\pi/n$ for
$j=0,\ldots,2n-1$ within each height. The number of roots of
$P_n$ strictly above a test point is the number of sign changes
in $P_0,\ldots,P_n$, omitting zeros. This follows from interlacing
or the Sturm recurrence. The program bisects the height interval
$166$ times and uses weight
$(1-z^2)/(n^3 P_{n-1}(z)^2)$ for the node at height $z$.
In units of $2^{-270}$, a scalar Legendre recurrence at a fixed
dyadic argument has error at most $j(j+1)/2$ at degree $j$
by Appendix~\ref{sec:reverse}. A sign too close to zero is
resolved with integer rescaling by $j!2^{270j}$. Across the final
bracket the derivative bound $n^2$ suffices for the weights.
Longitude cosines and sines use $100$ terms of each arctangent
in Machin's formula for $\pi$ and Taylor polynomials through
orders $150$ and $151$. Each trigonometric remainder is below
one working unit. The positive filter multipliers use the exact
recurrence of Section~\ref{sec:comp}.
\subsection{Smaller witnesses by integrating over cells}\label{sec:cells}
A cell partition gives similar ratios with fewer settings.
Let $k$ denote the kernel with multipliers $1,c_l/\beta$ of
Theorem~\ref{th:lower}. The next matrices also use its two cited
inputs.

\begin{corollary}\label{th:cells}
There are integer matrices of orders $20000$ and $77500$ with
three-dimensional vector-to-sign ratios above $1.44434387$
and $1.4444$, respectively. The second witnesses nonlocality
at visibility $0.692329$.
\end{corollary}

\begin{proof}
Partition the northern hemisphere into $q$ equal intervals in
colatitude, with width $h=\pi/(2q)$ and centers
$\theta_j=(j+\tfrac12)h$, indexing from zero. In each band put
$m_j$ cells of equal longitude width centered at $2\pi i/m_j$,
$0\le i<m_j$. Use the cell centers as unit vectors.
For total size $N$ use the following parameters.
\[
\begin{array}{crrcc}
N&q&s& (m_j)_{j<4}\text{ for Alice}&(m_j)_{j<4}\text{ for Bob}\\ \hline
20000&89&353&(7,9,15,22)&(8,10,17,23)\\
77500&174&700&(7,9,15,22)&(8,10,17,23)
\end{array}
\]
Use the nearest integer to $s\sin\theta_j$ for $4\le j<q-1$,
then take $m_{q-1}$ to bring the sum to $N$. All counts from
$j=4$ onward exceed $22$. On the northern hemisphere use
probability measure $\nu=2\sigma$. For cells $D_i,E_j$ of the
two partitions put
\[
 H_{ij}=\int_{D_i}\int_{E_j} k(x\cdot y)\,d\nu(y)d\nu(x).
\]
Any signs on the cells extend to odd signs on the full sphere.
Since $k$ is odd, this proves $C(H)\le M<\capvis$ with no
quadrature error.

For each partition and odd $l\le21$ put
\begin{align*}
 A_l&=\sum_j\cos\theta_j\int_{jh}^{(j+1)h}
                 P_l(\cos t)\sin t\,dt,\\
 B_l&=\sum_j\sin\theta_j\,\frac{\sin(\pi/m_j)}{\pi/m_j}
             \int_{jh}^{(j+1)h} P_l'(\cos t)\sin^2t\,dt.
\end{align*}
Use primes on $A_l,B_l$ for Bob's partition.
The score on the specified vectors is $\sum_l\lambda_l Q_l$
with
\begin{equation}\label{eq:cellscore}
 Q_l=(2l+1)\left(A_l A_l'+\frac{B_l B_l'}{l(l+1)}\right).
\end{equation}
Indeed a harmonic of longitude frequency $m$ integrated
against the vertical coordinate at cell centers survives the
longitude sum in a band only if $m_j$ divides $m$. For either
horizontal coordinate the condition is divisibility of $m-1$
or $m+1$, from the two complex exponentials of that coordinate.
When contracting the two horizontal components, only opposite
exponentials pair. Thus the same integer must be divisible
by both counts, one on each side. The least common multiple of
any such two counts exceeds $22$. Hence the vertical contribution
uses only frequency zero and the horizontal contribution only
frequency one. Integration over the longitude cell at frequency
one gives the displayed sine factor. The addition formula gives
\eqref{eq:cellscore}, with the horizontal factor $1/(l(l+1))$
coming from the factorial ratio for order one.

For each size we verified
\[
\begin{array}{crr}
 N&Q_1\text{ exceeds}&\sum_{l\ge3}|Q_l|\text{ is below}\\ \hline
20000&0.99994762721&0.000000000375\\
77500&0.99998648609&0.000000000025
\end{array}
\]
where the sum ends at degree $21$. Since $|\lambda_l|\le1$,
we may take the respective score lower bounds $a_N$ to be
$0.999947626$ and $0.999986486$.
Choose integer entries $J_{ij}$ within one of $10^{20}H_{ij}$.
The resulting vector-to-sign ratio is at least
\[
 \frac{a_N-10^{-20}N^2}{\capvis+10^{-20}N^2}.
\]
Both claims follow by rational comparison, including a strict
violation at the indicated visibility for $N=77500$.
\end{proof}

The program \texttt{cells.py} uses the trigonometric intervals of
\texttt{witness.py} and integrates each monomial of the
differentiated Legendre polynomials. For
$I_{ab}=\int\sin^a t\cos^b t\,dt$ on a band, square brackets
denoting endpoint differences, it uses
\[
 (a+b)I_{ab}=(a-1)I_{a-2,b}-[\sin^{a-1}t\cos^{b+1}t]
\]
for $a\ge1$, omitting a zero term. For $a=0$ use
$bI_{0b}=(b-1)I_{0,b-2}+[\sin t\cos^{b-1}t]$ for even $b\ge2$.
It also returns individual entries using all longitude orders
in the addition formula. In each cell the average exponential
of order $m$ is its value at the center times
$\sin(m\pi/m_j)/(m\pi/m_j)$, interpreted as one at zero.

The second calculation, \texttt{rings.py}, uses the endpoint
primitive of $P_l$ for $A_l$ and the identity
\[
 (1-z^2)P_l'(z)
 =\frac{l(l+1)}{2l+1}(P_{l-1}(z)-P_{l+1}(z))
\]
for $B_l$. It integrates the cosine series for the even
degrees from Section~\ref{sec:overlap}. At scale $10^{60}$
the formula $\pi=4(\arctan(1/2)+\arctan(1/3))$ with $110$
terms costs at most $890$ units. Reflection to the first
quadrant and Taylor expansion through degree $140$ cost fewer
than $1200$ units in total per cosine or sine, including the
angle error. Indeed after the first term the successive error
multipliers are at most $1/4$, and the Taylor remainder is below
one unit. The nonnegative cosine coefficients sum to one.
Each endpoint value or primitive therefore costs fewer than
$3000$ units including floors. The code checks the rounded
counts. With at most $174$ bands and $m_j<1024$, the errors
in each $A_l,B_l$ are below $10^{14}$ units by substitution,
using $|P_l|\le1$ and $|P_l'|\le231$. All computed absolute
moments are at most one. Thus $10^{-40}$ covers the error in
the final sum over eleven degrees.
\section{Auditing the two integer examples in dimension three}\label{sec:matrices}

We checked both order-three examples from the data repository
\cite{IBBdata} cited in \cite{IBB}. A single sign assignment and
a bound for arbitrary Hilbert-space vectors suffice to exclude an
integer matrix at the target. They avoid any reliance on the
exhaustiveness of a sign search. For the two files the enclosures
are as follows. Here $C_0$ is an attained sign value.
\begin{center}
\begin{tabular}{crrr}
File & $C_0$ & Lower bound on $Q_3$ & Upper bound on $Q_3$\\ \hline
$M_{97}$ & $1392129$ & $2000019.04670521$ & $2000019.04670537$\\
$M_{81\times321}$ & $320975385$ & $461802238.550103$ & $461802238.550134$
\end{tabular}
\end{center}
Both satisfy $173 Q_3 < 250 C_0 \le 250 C$. In the same order
the two ratios obey
\begin{align*}
 Q_3(M_{97})/C_0&<1.4366621532239,\\
 1.4387465834805<Q_3(M_{81\times321})/C_0&<1.4387465834807 .
\end{align*}
The numerical score
$2.000072\cdot10^6$ and ratio $1.436700$ in the first row of
\cite[Table~4]{IBB} therefore cannot be attained on the pinned
\texttt{M97.txt}. This comparison concerns the specific integer
file. The earlier ratio $1.43670$ in \cite[Table~2(b)]{DVP}
concerns the high-precision instance. Our check leaves that
result and the question of optimality of the supplied signs
untouched.

For reproducibility, \texttt{matrices.json} records the integers
and the supplied row signs of \cite{IBBdata}. The $81$-by-$321$ instance was contributed
by S.~Designolle, as acknowledged in \cite{IBB}. The program
\texttt{matrices.py} verifies the hashes of the reconstructed
tab-separated files. For each row assignment $a$ it evaluates
$C_0=\|M^{\mathsf T}a\|_1$. A vector is specified by two integers
$x,y$ and a sign $s$. With $T=10^{11}$ the vector is
\[
 \frac{(2Tx,2Ty,s(T^2-x^2-y^2))}{T^2+x^2+y^2}.
\]
For the lower bound, sum the scores on the specified vectors,
flooring each term in units of $10^{-17}$.

For the upper bound let $D=10^{10}$ and take the positive
integers $p_i,q_j$ in the file. We certify
\[
 \begin{pmatrix} \operatorname{diag}(p)/D & -M\\
   -M^{\mathsf T}& \operatorname{diag}(q)/D\end{pmatrix}\succeq0 .
\]
Summing the quadratic form over vector coordinates bounds the
score by $(\sum_i p_i+\sum_j q_j)/(2D)$. In the Schur complement
of the second diagonal block, use scale $R=10^{17}$ and subtract
$\sum_j\lfloor R D M_{ij}M_{kj}/q_j\rfloor$ at entry $(i,k)$
from the scaled first diagonal block. Each entry erring by at
most the column count $n$, a further subtraction of $mn$ times
the identity gives a lower bound in positive semidefinite order
for an $m$-by-$n$ matrix. Fraction-free elimination checks strict
positivity of every leading principal minor, with zero remainder
on every division. A simultaneous sign reversal of one vector list
covers the opposite score.
\appendix
\section{Integer enclosures for the profiles}\label{sec:arith}

We give details of~\eqref{eq:tau}. A forward recurrence with
a fixed absolute precision can lose the small initial values at
large order $m$. The checker stores an exponent for the growing part
and uses a different error estimate once the recurrence oscillates.
The bounds below apply to $K\le2048$, $N,H$ powers of two at most
$4096$ and absolute heights at most $7/8$, as checked in the
programs. Put $R=2^{192}$, $D=2^{100}$ and $S=2^{47}$. We describe
stored numbers after division by their indicated scales.

\subsection{Recurrences}\label{sec:rec}
Fix $z=j/H\ge0$ and suppress $m$ on functions of degree $n$.
Let $r=\sqrt{1-z^2}$ and
$\kappa_m=\prod_{a=1}^m\sqrt{(2a+1)/(2a)}$.
The diagonal inputs are
\[
 q_m(z)=\kappa_m r^m,\qquad U_m(z)=\kappa_m J_m(z),
\quad J_{-1}=-\arcsin z,\quad J_0=1-z .
\]
Integration by parts gives
$J_m=(mJ_{m-2}-z r^m)/(m+1)$ for $m\ge1$.
For internal even degrees take $U_n=\int_z^1q_n(t)\,dt$.
For the required odd degrees use the definition in
Section~\ref{sec:cert}. The two parities of $U$ evolve separately.

Let $a_m=0$ and, for $n>m$, put
\[
 a_n=\sqrt{\frac{n^2-m^2}{4n^2-1}},\qquad
 \alpha_n=1/a_n,\qquad\beta_n=a_{n-1}/a_n .
\]
With missing entries set to zero, the recurrences are
\begin{align}
 q_n&=\alpha_n z q_{n-1}-\beta_n q_{n-2},\label{eq:qrec}\\
 U_n&=\frac{\alpha_n(1-z^2)q_{n-1}+(n-2)\beta_n U_{n-2}}{n+1}.
 \label{eq:urec}
\end{align}
The first is the associated Legendre recurrence. For the second,
differentiate $(1-z^2)q_{n-1}$ and use the first to get
$-(n+1)a_n q_n+(n-2)a_{n-1}q_{n-2}$. The endpoint term vanishes
at $1$ or, for odd $n,m$, at $0$ by parity.

\subsection{Initial errors}
The driver uses integer floors at scale $R$, including integer
square roots. It evaluates $\arcsin z$ starting with $z$ and term
ratios
\[
 z^2(2k+1)^2/((2k+2)(2k+3))\le49/64 .
\]
Each rounded term differs by less than $5/R$ by geometric summation.
Stop after $640$ ratios or at a rounded zero. The remaining tail
is at most $(49/64)^{640}/(1-49/64)$ in the first case and at
most $5/(R(1-49/64))$ in the second. The total error is below
$2^{-170}$.

Store $r^m$ as a mantissa in $[1,2)$ times $2^{-e}$. Each
multiplication by $r$ is followed by the exact doublings needed
to return to that interval. Since $r\ge\sqrt{15}/8$, each
multiplication, including the error in the square root, changes
the ratio to the exact product by a factor within $6/R$ of one.
For $\kappa_m$ the same bound holds without rescaling.
Over at most $4095$ steps $(1+6/R)^{4095}-1<2^{-177}$.
It follows that the errors in the mantissa and in $\kappa_m$
are below $2^{-170}$, using $\kappa_m<10$ as shown in Appendix~\ref{sec:reverse}.
The coefficient on the old $J$ is less than one, so the errors in
the $J_m$ are below $2^{-153}$ by summation. On converting to
scale $D$, both the initial scaled mantissa of $q$ and the
integral $U$ have error at most $2/D$.

For the angles in~\eqref{eq:hcoeff}, use
$\pi=16\arctan(1/5)-4\arctan(1/239)$ with the first $100$ terms
of each alternating series. The tail and floors cost less than
$2100/R$. Starting with $0,1$ as first-quadrant cosine values,
reflection and $\sqrt{(1+x)/2}$ fill the refined dyadic grids.
At refinement $k$ the smallest new cosine is at least $2^{-(k+1)}$
by concavity of sine on $[0,\pi/2]$. The difference of squares
therefore bounds the propagated error by $2^k$ times the input
error plus $1/R$. There are at most $12$ refinements. The result
has error below $2^{-100}$ before conversion. In the sinc ratio the
factor $2N/m$ for $m>0$ is at most $8192$. The stored sines,
cosines and sinc factors all have error at most $2/S$.

\subsection{Local residuals}
The core uses $D$ for~\eqref{eq:qrec}--\eqref{eq:urec}.
For integers $s=2^{50}a+b$ and $t=2^{50}c+d$, where
$0\le b,d<2^{50}$, its product is
\[
 ac+\left\lfloor (ad+bc)/2^{50}\right\rfloor .
\]
This differs from $st/D$ by less than two integer units. It
avoids a product of two $100$-bit fractions in a single machine word.
The driver floors $\alpha_n,\beta_n$ using integer square roots
at scale $D$. The coefficients in~\eqref{eq:urec} are then
obtained by integer division. We use
\[
 \alpha_n\le96,\quad 0\le\beta_n<2,\qquad
 \alpha_n/(n+1)\le1,\quad 0\le(n-2)\beta_n/(n+1)\le1 .
\]

The two most recent $q$ values share an exponent $e$. A new
mantissa larger than $16$ in absolute value causes both stored
numbers to be halved until the test passes or $e=0$, with a matching
decrease of $e$. Multiple right shifts have the effect of one floor.
The program checks mantissa magnitudes at most $128$ and integral
magnitudes below $3$. Denote by $\widehat q_n$ the number at
the end of its own step. Its residual in~\eqref{eq:qrec} has
magnitude at most
\begin{equation}\label{eq:resid}
 (512/D)2^{-e_n},
\end{equation}
where $e_n$ is the output exponent. To see this, including the
two coefficient floors costs at most $256$ units, the product by
$z$ costs at most $2\cdot96$, and the two outer products cost
at most four. Re-rounding the older copy and shifting the new
result cost at most three more in the output scale. Similarly
the residual in~\eqref{eq:urec}, using $\widehat q_{n-1}$, is
at most $512/D$. The two coefficients cost at most two units
each before multiplication. Conversion of $q$ from its exponent
costs one unit and the three products cost at most six in all.
Both $z$ and $1-z^2$ are exactly representable.

\subsection{Propagation through the two regimes}
For $m\ge1$ the $a_n$ increase. First take the consecutive
indices $n>m$ for which $z\ge2a_n$. The exact $q_n$ are
positive and nondecreasing there, by~\eqref{eq:qrec}. The code
checks that the output mantissa is at least $1/4$ there,
so~\eqref{eq:resid} is at most $(2048/D)|\widehat q_n|$.
Writing $b_n=(\widehat q_n-q_n)/q_n$, the first differences satisfy
\[
 b_n-b_{n-1}=\frac{a_{n-1}q_{n-2}}{a_nq_n}
 (b_{n-1}-b_{n-2})+\frac{\text{residual at }n}{q_n}.
\]
At the first step the first term is zero. Its multiplier is at
most one thereafter. Thus the maximum relative error $b_*$,
including the diagonal, satisfies
\[
 b_*\le4/D+\frac{2048}{D}\frac{4095\cdot4096}{2}(1+b_*).
\]
This gives $b_*<(9/4)\,2^{-67}$. Since $|q_n|<91$, absolute errors
on this part are at most $2^{-59}$.

Let $t$ be the first index $n>m$ with $z<2a_n$, if any.
For successive errors $u,v$ at indices $n,n-1$ put
\[
 E_n(u,v)=u^2+v^2-(z/a_n)uv,\qquad
 d_n'=1-z^2/(4a_n^2).
\]
Under the homogeneous recurrence,
\[
 a_{n+1}^2 E_{n+1}=a_n^2 E_n+(a_{n+1}^2-a_n^2)u^2 .
\]
As $E_n\ge d_n' u^2$, the norm $\sqrt{E_n/d_n'}$ cannot
increase under this propagation. The first two errors at $t,t+1$
are at most $4\cdot2^{-59}$ and $10\cdot2^{-59}$ by direct
substitution, omitting any index past the cutoff. We have
$d_{t+1}'\ge1/(8(t+1))$. Indeed this is immediate if $d_t'\ge1/8$.
Otherwise $z\le7/8$ implies
$m^2-1/4>(t^2-1/4)/8$, and
\[
 d_{t+1}'\ge1-a_t^2/a_{t+1}^2
 =\frac{(m^2-1/4)(2t+1)}
 {(t^2-1/4)((t+1)^2-m^2)} .
\]
Thus $1/\sqrt{d_n'}\le182$ from $t+1$ onward.
The norm at $t+1$ is at most $182\cdot14\cdot2^{-59}$, and
each subsequent step adds at most $182\cdot512/D$.

For $m=0$ the $a_n$ decrease for $n\ge1$ and are at least
$1/2$. Now $a_n\sqrt{E_n}$ is nonincreasing under the homogeneous
recurrence and $d_n'\ge15/64$. The first error is bounded by
$516/D$ and every additional residual adds at most $512/D$ to
this norm. In all cases the absolute error in $q$ is below
$2600\cdot 2^{-59}$. Finally,
\[
 \sum_{n=m+1}^{4095}\frac{\alpha_n}{n+1}
 \le2\sum_{j=1}^{4095}j^{-1}<18 .
\]
The error in $U$ is below $2^{-43}$ by~\eqref{eq:urec}.

\subsection{Dot products and the final error}
Set $\epsilon=1/S$. For odd $n$, $|U_{nm}|\le1$ by
Cauchy--Schwarz. Including conversion to $S$, the integral error
is at most $17\epsilon$. Each trigonometric entry with its
interpolation weight is divided between the two neighboring
heights by flooring one share and using the remainder for the
other. The total absolute error of these two shares is at most
$4\epsilon$, including the initial angular error. Combining them
with the integrals costs at most $17\epsilon+4\epsilon(1+17\epsilon)$
per sector. Flooring the average, multiplying by the sinc factor
and flooring again gives total error less than $32\epsilon=2^{-42}$
in either real component.

For each odd degree $n$ the real component at $m=0$ has weight
one, and the $2n$ real components of positive orders have weight
two each. The total squared-error weight is $4K^2+K$.
The Euclidean error on the retained modes is therefore at most
$\sqrt{4K^2+K}\,2^{-42}<\Delta$. Both exact coefficient vectors
have norm at most one. Expanding the perturbed inner products
and applying Cauchy--Schwarz over degrees bounds the sum of
absolute errors by $2\Delta+\Delta^2$. The same calculation
applies to the average energies. Convex mixing preserves both
estimates, proving~\eqref{eq:tau}.

The C++20 core uses two's-complement signed $128$-bit intermediates
on little-endian hosts. The split products have inputs at most
$128D$ in absolute value and all partial products fit in $128$ bits.
The largest sum of absolute angular weights on a half-circle is
at most $N(S+3)$, so a dot product before rescaling is bounded
by $3SN(S+3)$. The final component integers have magnitude below
$4S$. Even summing both energies over every retained mode stays
below $128(L+1)^2 S^2<2^{127}$. The driver performs the final
weighted sums and comparisons with unbounded integers.
\section{An independent projection by descending order}
\label{sec:reverse}

The second projection uses a fixed odd degree $n$ and starts at
order $n$. It has a different initial scaling, recurrence,
angular integral and filter computation. We describe its bounds
so either check can be run on its own.

\subsection{A different meridian recurrence}
Write $q_m=q_{nm}$, $U_m=U_{nm}$ in this appendix. Put
$r=\sqrt{1-z^2}$, $c_m=\sqrt{(n+m)(n-m+1)}$ and set
$q_{n+1}=U_{n+1}=0$. For $m=n,n-1,\ldots,1$ use
\begin{align}
 q_{m-1}
 &=\frac{2m}{c_m}\frac{z}{r}\,q_m-
      \frac{c_{m+1}}{c_m}q_{m+1},\label{eq:down}\\
 U_{m-1}
 &=\frac{2m}{(m+1)c_m}r q_m+
      \frac{(m-1)c_{m+1}}{(m+1)c_m}U_{m+1}.\label{eq:downint}
\end{align}
Differentiating the Legendre differential equation $m-1$ times
gives the first formula after multiplication by the normalizing
factors. The derivative of $r q_m$ equals
$c_{m+1}q_{m+1}-(m+1)(z/r)q_m$. Substitute~\eqref{eq:down}
and integrate against $\sgn(t-z)\,dt/2$. The derivative term gives
$-r q_m(z)$ since the polar boundary terms vanish. This proves
the second recurrence.

Set $D'=2^{102}$ and $R'=2^{172}$. For $z=j/H$, compute
$(H^2-j^2)^n$ exactly as a positive integer $v$. Choose $k$
so $2^{2k}\le v<2^{2k+2}$. Integer square roots give
$\lfloor R'\sqrt v/2^k\rfloor$ and
$\lfloor R'\kappa_n\rfloor$, using
$\kappa_n^2=(2n+1)\binom{2n}{n}/4^n$.
The exponent is $n\log_2 H-k$. Thus the diagonal mantissa has
absolute error below $2/D'$ on conversion. Here
$\kappa_n\le(2n+1)^{1/4}<10$ by induction on the central
binomial coefficient.

For the diagonal integral, start the $J$ recurrence in
Appendix~\ref{sec:arith} with
$-2\arctan(z/(1+r))$. Floor $r$ and then the ratio in units of
$1/R'$. The ratio error is at most $2/R'$ and both ratios
are at most $3/5$. The $180$ alternating terms are evaluated
backwards by multiplying by the negative squared ratio and
adding the next coefficient. Each step costs at most $2/R'$
in local rounding. Geometric summation and the omitted tail give
error below $32/R'$ after doubling, including the error in the
argument. Each odd step of the $J$ recurrence costs at most
$2/R'$ plus the preceding error. The product with $\kappa_n$,
floored at scale $D'$, has error below $2/D'$.

\subsection{Stability}
The two most recent $q$ mantissas have a common exponent with
the same rescaling rule as in Appendix~\ref{sec:arith}. The
product splits after $51$ bits. The first two scalar coefficients
$2m/c_m$ and $c_{m+1}/c_m$ are at most $96$ and $1$.
They and $r,z/r$ are floored at scale $D'$ by integer square
roots. With the checked mantissa limit $128$, the error from
flooring $z/r$ in~\eqref{eq:down} costs at most $96\cdot128$
units. The inner product rounding costs at most $2\cdot96$ more,
the coefficient floors at most $257+128$, and the two outer
products and rescalings at most ten. Thus the local residual is
bounded by $(2^{14}/D')2^{-e}$ in the output exponent $e$.
The same bound without $2^{-e}$ applies in~\eqref{eq:downint},
whose scalar coefficients are at most one and whose stored
integrals are checked below two in absolute value.

Write $x_m=2mz/(r c_m)$ and $\gamma_m=c_{m+1}/c_m$.
While $x_m\ge2$, the exact values are positive nondecreasing
in the order of computation. The mantissas are checked to be at
least $1/4$. The same relative first-difference argument as in
Appendix~\ref{sec:arith} now gives
\[
 b_*\le 4/D'+\frac{2^{16}}{D'}\frac{4095\cdot4096}{2}(1+b_*).
\]
This gives absolute errors below $2^{-56}$ since $|q_m|<91$.

In the remaining part $0\le x_m<2$.
For $E_x(u,v)=u^2+v^2-xuv$ use the norm
$\sqrt{E_x(u,v)/(2-x)}$. If $x$ is the previous parameter,
$y=x_m$ the next one and $\gamma=\gamma_m$, then
$0\le y\le\gamma x$ and $0<\gamma\le1$ whenever both
parameters are in this part. Under homogeneous propagation,
\[
 E_y(yu-\gamma v,u)=\gamma^2 E_{y/\gamma}(u,v)
                    +(1-\gamma^2)u^2 .
\]
For $0\le z'\le x$ one has
$E_{z'}/(2-z')\le E_x/(2-x)$ by resolving along $u\pm v$.
Also $u^2\le E_x/(1-x^2/4)$. Consequently, if
$N^2=E_x/(2-x)$, the displayed right side is at most
\[
 \big[\gamma^2(2-y/\gamma)+(1-\gamma^2)4/(2+x)\big]N^2
 \le(2-y)N^2.
\]
The last inequality uses $y\le\gamma x$ and
$\gamma\le2/(1+\gamma)$. The norm therefore cannot increase
without a new residual.

The first two errors after the transition are at most $4$ and
$10$ times $2^{-56}$, by direct substitution. From the second
step onward $2-x_m\ge2/4095$ since
$x_{m-1}\le (m-1)x_m/m$. Thus $1/\sqrt{2-x_m}\le46$.
At most $4095$ subsequent residuals add at most $46\cdot
2^{14}/D'$ each to the norm. Retain the resulting bound
\[
 B_*=46\cdot14\cdot 2^{-56}+4095\cdot46\cdot2^{14}/D'.
\]
Each component has error at most $\sqrt2 B_*<2^{-46}$.
In~\eqref{eq:downint}
the coefficients on $r q_m$ sum to at most
$2\sum_{j=1}^n(nj)^{-1/2}\le4$. Including the rounding of the
integral recurrence gives an error bounded by
$4\sqrt2 B_*+4096\cdot2^{14}/D'<2^{-44}$.

\subsection{Angular integrals and multipliers}
The second program evaluates longitude integrals directly.
For example, a cosine contributes the difference of the endpoint
sines divided by $m\pi$ for $m>0$. At scale $2^{76}$ each sine
divided by $\pi$ is checked within two units using the directed
half-angle intervals of Section~\ref{sec:finite}. Dividing an
endpoint difference between adjacent heights and keeping the
remainder on one of them adds less than two units of total
absolute error. For $m=0$ the initial weights are exactly $1/N$.
Group the entries for each height and then divide by $m$ when
positive, truncating to the $2^{-58}$ mesh. The total weight
error for one component is at most
$6N/2^{76}+4096/2^{58}$. The integrals are also floored at
scale $2^{58}$. The check on the sum of absolute stored weights
is two in real units. The final dot products, floored to
$2^{-50}$, therefore have errors below $2^{-42}$ per component.
The last argument in Appendix~\ref{sec:arith} proves the same
aggregate bound~\eqref{eq:tau}.

For~\eqref{eq:filterrec} this program keeps all coefficients and
floors each division directly, with no initial common multiplier.
Let $e_i(t)$ be the error polynomial after step $i$.
On $[-1,1]$ the local residual is at most $K+i+1$ since
$|P_j(t)|\le1$. For the homogeneous scalar recurrence,
\[
 e_i-t e_{i-1}=\frac{i-1}{i}(t e_{i-1}-e_{i-2}).
\]
Thus the seminorm
$\sqrt{e_i^2+e_{i-1}^2-2t e_i e_{i-1}}$ increases by at most
the local residual at each step. Summing twice starting from zero
bounds $\|e_i\|_\infty$ by $i(i+1)(K+i+1)/2$.
Multiplying by an upper integer bound for $\|B\|_2$ and using
Cauchy--Schwarz bounds the error in the numerator of $d_i$.
The final comparison uses the lower endpoint at degree one and
the larger absolute endpoint at every other retained degree.
\section*{Reproducibility and sources}

Run \texttt{python3 verify.py} in the certificate directory for
the complete set of new checks. For the main bound alone use
\texttt{python3 check.py} to rebuild
the moment sums from the heights and check Theorem~\ref{th:main}.
This uses the standard library and a C++20 compiler supporting
signed $128$-bit integers. The independent calculation
\texttt{python3 orders.py} uses the method of Appendix~\ref{sec:reverse}.
The checks \texttt{python3 degree9.py} and \texttt{python3 cartesian.py} use
only the Python standard library.
For Theorem~\ref{th:over}, run
\texttt{python3 verify.py --only overlaps}. This checks the
interval models of Theorem~\ref{th:windows} by \texttt{windows.py}
and \texttt{rodrigues.py} before running \texttt{overlaps.py}
and \texttt{cones.py}. The verifiers \texttt{settings.py}
and \texttt{zonotope.py} check the two sign distributions in
Theorem~\ref{th:settings}. The symmetry bounds in
Theorem~\ref{th:rotate} are checked by \texttt{rotations.py}
and \texttt{orthogonal.py}. Run \texttt{templates.py}
and \texttt{meridian.py} for Theorem~\ref{th:fixed}, with
the same compiler requirements.
The files \texttt{matrices.py} and \texttt{prices.py} check
the comparisons of Section~\ref{sec:matrices}. For Theorem~\ref{th:lower},
\texttt{axes.py} and \texttt{potential.py} check the new
angular comparison from the two cited estimates. They do not
reprove the discrete searches of \cite{Dyadic}. For the finite
matrices in Corollary~\ref{th:cells}, use \texttt{cells.py}
and \texttt{rings.py}.
Source and data accompany this
paper in the \href{https://github.com/nazeeh111/open-physics/tree/main/problems/werner-projective}{project repository}.
The data in the \texttt{anc} directory of the source bundle
suffice to check all new comparisons offline, without an
optimization package. The cited discrete searches have their
own archive.

The profile search modifies the sign data of Marseille Team
Maths \cite{MTMdata}, distributed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The tangent-field bound is theirs. The profile-dependent latitude
test, the degree-$13$ comparison and the dyadic lower bound are
due to Pokutta \cite{IOL}. Our averaging
argument starts with the cap inequality of \cite{Dyadic},
including its kernel coefficients. We use a different
density and estimate the two resulting errors as functions of
the dot product with the first moment axis.
The integer matrices and their row signs are from \cite{IBBdata}.
The rational vector assignments and dual prices are our
computations.


\begin{thebibliography}{10}

\bibitem{AGT}
A.~Ac\'{\i}n, N.~Gisin and B.~Toner,
\emph{Grothendieck's constant and local models for noisy entangled
quantum states}, Phys.\ Rev.\ A \textbf{73} (2006), 062105.
\href{https://doi.org/10.1103/PhysRevA.73.062105}{doi:10.1103/PhysRevA.73.062105}.

\bibitem{FW}
S.~Designolle, G.~Iommazzo, M.~Besan\c con, S.~Knebel, P.~Gel\ss{}
and S.~Pokutta, \emph{Improved local models and new Bell inequalities
via Frank--Wolfe algorithms}, Phys.\ Rev.\ Research \textbf{5} (2023),
043059.
\href{https://doi.org/10.1103/PhysRevResearch.5.043059}{doi:10.1103/PhysRevResearch.5.043059}.

\bibitem{DVP}
S.~Designolle, T.~V\'ertesi and S.~Pokutta,
\emph{Better bounds on finite-order Grothendieck constants with
applications to Bell nonlocality}, Phys.\ Rev.\ A \textbf{113}
(2026), 022401.
\href{https://doi.org/10.1103/m5mn-c5dx}{doi:10.1103/m5mn-c5dx}.

\bibitem{Kri}
J.-L.~Krivine, \emph{Constantes de Grothendieck et fonctions de
type positif sur les sph\`eres}, S\'eminaire Maurey--Schwartz
(1977--1978), expos\'es 1--2, 1--17.
\href{https://www.numdam.org/item/SAF_1977-1978____A1_0/}{Numdam}.

\bibitem{MTM}
Marseille Team Maths,
\emph{The real Grothendieck constant of order four exceeds $3/2$},
December 2026.
\href{https://hexagonmath.org/2612.01243v2}{Hexagon 2612.01243v2}.

\bibitem{MTMdata}
Marseille Team Maths, \emph{Certificate archive for \cite{MTM}},
\href{https://doi.org/10.5281/zenodo.25087810}{Zenodo 25087810},
version 1.0, 2026.

\bibitem{IBB}
I.~M\'arton, E.~Bene, P.~Divi\'anszky and T.~V\'ertesi,
\emph{Exact classical bounds of bipartite correlation Bell inequalities
using improved branch-and-bound}, 2026.
\href{https://arxiv.org/abs/2611.22893}{arXiv:2611.22893}.

\bibitem{IBBdata}
I.~M\'arton et al., \emph{IBB}, data and code accompanying \cite{IBB},
\href{https://github.com/istvanmarton/IBB/tree/2da2732ac90cfa9eb52eeaff92b349fedb9d3daa/Examples}{Examples at revision 2da2732},
14 December 2026.

\bibitem{IOL}
S.~Pokutta, \emph{Bounds for finite-order Grothendieck constants},
\href{https://lemmata.iol.berlin/grothendieck-lower-bounds/}{Lemmata 2611.00009},
including the companions on dyadic rotations and profile-dependent
latitudes, \href{https://github.com/ZIB-IOL/lemmata/tree/b44b8f3a5aba458a114655fc99d8528e7c15720c/docs/grothendieck-lower-bounds}{revision b44b8f3},
14 December 2026.

\bibitem{Dyadic}
S.~Pokutta, \emph{Dyadic rotations and the real Grothendieck
constant of order three}, 13 December 2026.
\href{https://lemmata.iol.berlin/grothendieck-lower-bounds/dyadic-rotations/}{Dyadic rotation proof} and
\href{https://github.com/ZIB-IOL/lemmata/blob/b44b8f3a5aba458a114655fc99d8528e7c15720c/docs/grothendieck-lower-bounds/certificate-k3-dyadic/verification.zip}{verification archive}
at the revision of~\cite{IOL}.

\bibitem{Zoo}
QIQCOP Zoo,
\href{https://qiqc-op.com/problem/op_f481af11654b3f28/}{\emph{Projective
Bell-locality threshold of two-qubit Werner states}}, 2026.

\bibitem{Singh}
G.~Singh, \emph{Hemisphere rigidity for odd spherical transforms and
the Grothendieck constant of order three}, 14 December 2026.
\href{https://hexagonmath.org/2612.01714v3}{Hexagon 2612.01714v3}.

\bibitem{Oksendal}
B.~\O ksendal, \emph{Stochastic Differential Equations.
An Introduction with Applications}, 6th ed., Springer, Berlin,
2003. \href{https://doi.org/10.1007/978-3-642-14394-6}{doi:10.1007/978-3-642-14394-6}.

\bibitem{Rogosinski}
W.~Rogosinski, \emph{On the coefficients of subordinate functions},
Proc.\ London Math.\ Soc.\ (2) \textbf{48} (1945), 48--82.
\href{https://doi.org/10.1112/plms/s2-48.1.48}{doi:10.1112/plms/s2-48.1.48}.

\bibitem{Werner}
R.~F.~Werner, \emph{Quantum states with Einstein--Podolsky--Rosen
correlations admitting a hidden-variable model}, Phys.\ Rev.\ A
\textbf{40} (1989), 4277--4281.
\href{https://doi.org/10.1103/PhysRevA.40.4277}{doi:10.1103/PhysRevA.40.4277}.
\end{thebibliography}
\end{document}